\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Odd q-Zeta Weights and Two-Point Obstructions in Degree-Zero Donaldson-Thomas Theory},pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\OO}{\mathcal O}
\newcommand{\kk}{\mathbf k}
\newcommand{\jj}{\mathbf j}
\newcommand{\EE}{\mathbf E}
\newcommand{\D}{\mathcal D}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\vir}{\mathrm{vir}}
\newcommand{\cV}{\mathcal V}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\tabtitle}[2]{%
  \refstepcounter{table}\label{#1}%
  {\normalfont\small\textbf{Table~\thetable}\quad #2\par}\nobreak\smallskip}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\trc}{\operatorname{Tr}}
\newcommand{\proj}{\mathsf R}
\newcommand{\markall}{[\theta_1\cdots\theta_r]}
\title{Odd $q$-Zeta Weights and Two-Point Obstructions\\in Degree-Zero Donaldson--Thomas Theory}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We study connected generating series of tautological Chern characters in degree-zero Donaldson--Thomas theory on smooth quasi-projective threefolds with a torus action and projective fixed locus. For $r$ insertions of total index $D$, we ask when these series can be expressed as linear combinations of products of odd $q$-zeta values and their derivatives of total weight at most $D+r+2$. The bound holds for all lists of indices and all choices of equivariant line bundles if and only if two of the three tangent weights sum to zero at each fixed point. When this condition fails, the least total index of a violation is six, seven or eight. We give examples realizing each possibility. A universal integral formula reduces the first obstruction to a two-point calculation at total index six. To decide the bound for all insertions, it suffices to test two insertions of index four through degree $85$ in $q$, letting their common line bundle vary. Second differences in the line bundle recover a bilinear form on divisors and yield a finite test using only the first $40$ positive-degree coefficients.
\end{abstract}

\section{Introduction and main results}

A line bundle on a smooth threefold gives a tautological bundle on each Hilbert scheme of points. Okounkov~\cite[\S3.4, Conjecture~3]{O} proposed that the indices of its Chern characters bound the weight of the associated connected Donaldson--Thomas series in odd $q$-zeta values and their derivatives. We characterize the torus actions that preserve this bound in all degrees and determine the first total index at which it can fail for any other action.

The first obstruction occurs at total index six. It separates into a universal series and the integral of the cube of a tangent characteristic class. This integral can vanish by cancellation among different fixed components. Twisting two insertions by a common line bundle allows us to pair the same cube with one or two divisors. On a smooth projective compactification of each connected component, two divisors suffice to compare fixed points. This comparison turns a question about all connected series into a condition on the three tangent weights at each fixed point.

\subsection{Connected series}
Let $Y$ be a smooth complex quasi-projective threefold with an action of an algebraic torus $T$ and projective fixed locus $Y^T$. We use rational equivariant cohomology, graded by complex degree, and identify an additive weight with the first Chern class of its character. Write $F_T=\operatorname{Frac} H_T^*(\mathrm{pt},\Q)$ and $e_T$ for the equivariant Euler class.

For $n\ge0$, let $\Hilb^n(Y)$ be the Hilbert scheme of length-$n$ subschemes, with virtual class $[\Hilb^n(Y)]^{\vir}$ of dimension zero from the ideal sheaf obstruction theory. We use equivariant localization for integrals on $Y$ and virtual localization on the Hilbert scheme. The latter has proper fixed locus. Indeed, $T$ is connected, so a fixed zero-cycle is supported on $Y^T$, and the Hilbert--Chow morphism is proper. For a $T$-linearized line bundle $E$ write $E^{[n]}$ for the tautological bundle with fiber $H^0(Z,E|_Z)$ over $[Z]$. For a bundle with Chern roots $x_\alpha$ we use $\ch_k=\sum_\alpha x_\alpha^k/k!$, with $\ch_0$ the rank.

Fix $r\ge1$, a list $\EE=(E_1,\ldots,E_r)$ of such line bundles and a list $\kk=(k_1,\ldots,k_r)$ of nonnegative integers. Repetitions are allowed. Set
\[
 D=\sum_{i=1}^r k_i,\qquad w=D+r+2 .
\]
We use $q$ as a formal variable. Introduce commuting markers $\theta_1,\ldots,\theta_r$ with $\theta_i^2=0$. Brackets around a monomial extract its coefficient, with exponent zero for all omitted variables in the specified list. Thus $[q^n]$ acts on the $q$-series alone, while $\markall$ extracts the coefficient of the product of all markers. Write $\one_{P}$ for the indicator of a condition $P$. Empty sums and products are zero and one, respectively, and $\binom{x}{j}=\prod_{i=0}^{j-1}(x-i)/j!$ for $j\ge0$.

Define the connected series in $F_T[[q]]$ by
\begin{equation}\label{eq:def}
 C_{Y,\kk}(\EE)=[\theta_1\cdots\theta_r]\log
 \sum_{n\ge0}(-q)^n\int_{[\Hilb^n(Y)]^{\vir}}
 \exp\left(\sum_i\theta_i\ch_{k_i}(E_i^{[n]})\right)\,.
\end{equation}
Here $\Hilb^0(Y)$ is a point and $E^{[0]}=0$, so the logarithm is taken at constant term one. We write $\OO_Y$ for the equivariantly trivial line on $Y$ and omit $\EE$ if all its entries equal $\OO_Y$. For a family of insertions $g=(g_n)_{n\ge0}$ we also write
\begin{equation*}
 I_Y(g)=\sum_{n\ge0}(-q)^n\int_{[\Hilb^n(Y)]^{\vir}}g_n,\qquad
 \langle g\rangle_Y=I_Y(g)/I_Y(1)\,.
\end{equation*}
We suppress $n$ in the notation for the family. Normalization changes the logarithm by a term independent of all markers. For any $T$-linearized line bundle $L$ and $i\ge0$ put $p_i(L)=i!\ch_i(L^{[n]})$. For two lines $L,M$ and $i,j\ge0$ define the scaled covariance
\begin{equation}\label{eq:cov}
 T^Y_{ij}(L,M)=\langle p_i(L)p_j(M)\rangle_Y
 -\langle p_i(L)\rangle_Y\langle p_j(M)\rangle_Y
 =i!j!\,C_{Y,(i,j)}(L,M)\,.
\end{equation}
Indeed, the mixed coefficient of the logarithm is the mixed moment minus the product of the two means. The factorials replace Chern characters by power sums.

\subsection{The weight filtration}

For integers $v\ge1$ and $j\ge0$ define
\[
 Z(2v+1)=\sum_{h\ge1}\frac{q^{vh}(1+q^h)}{(1-q^h)^{2v+1}},
 \quad \D=q\frac{\mathrm{d}}{\mathrm{d}q},\quad
 \operatorname{wt}(\D^jZ(2v+1))=2v+1+j .
\]
For $a\ge1$ and $w\ge0$ define subspaces of $\Q[[q]]$ by
\[
 \cV_w^{[a]}=\operatorname{span}_{\Q}
 \left\{\prod_{i=1}^a\D^{j_i}Z(2v_i+1)\ \middle|\
 v_i\ge1,\ j_i\ge0,\ \sum_i(2v_i+1+j_i)\le w\right\},
 \qquad
 \cV_w^+=\sum_{a\ge1}\cV_w^{[a]} .
\]
The superscript $[a]$ counts exactly $a$ factors. We allow all positive counts in $\cV_w^+$ and take either space to be zero for a negative bound. Only $3a\le w$ can contribute. These spans require no independence between products or weights. For a $\Q$-algebra $F$ we identify $F\otimes_\Q V$ with the $F$-span in $F[[q]]$ of a rational subspace $V\subseteq\Q[[q]]$.

Write $c_i=c_i^T(TY)$ for the equivariant Chern classes of the tangent bundle. For $a\ge1$ set
\[
 \Delta_Y=c_1c_2-c_3,\qquad
 \mathfrak k_a(Y)=\left\{\int_Y\gamma\Delta_Y^a\ \middle|\ 
                  \gamma\in H_T^*(Y,\Q)\right\}\subset F_T .
\]
The class $\gamma$ is taken before localization. For subspaces $U\subseteq F_T$ and $V\subseteq\Q[[q]]$ we write $UV\subseteq F_T[[q]]$ for the rational span of the products $uv$ with $u\in U$ and $v\in V$. Following Okounkov~\cite[(8)--(10)]{O}, we interpret a depth lower bound as a span over products with at least the indicated number of factors. Then
\begin{equation}\label{eq:filter}
 \sum_{a\ge1}\mathfrak k_a(Y)\sum_{b\ge a}\cV_w^{[b]}
 =\mathfrak k_1(Y)\cV_w^+ \,.
\end{equation}
Indeed, $\mathfrak k_{a+1}(Y)\subseteq\mathfrak k_a(Y)$ since $\gamma\Delta_Y$ is again unlocalized, and the summand $a=1$ already gives the right-hand side. Pairing $\mathfrak k_a(Y)$ with \emph{exactly} $a$ factors would be a stronger requirement.

We say that the \emph{filtered bound} holds for the given data if $C_{Y,\kk}(\EE)$ belongs to $\mathfrak k_1(Y)\cV_w^+$ with $w=D+r+2$. Okounkov takes all the lines equal. We allow them to vary independently. For two insertions the bound implies
\begin{equation}\label{eq:necessary}
 T^Y_{ij}(L,M)\in F_T\otimes_\Q\cV_{i+j+4}^+ \,.
\end{equation}
Thus failure of~\eqref{eq:necessary} for $L=M$ also rules out the original prediction, even if all restrictions on depth and on the geometric coefficients are removed.

\subsection{A criterion in terms of tangent weights}
For a triple $(a,b,c)$ of weights let $\sigma_i$ be the elementary symmetric polynomial of degree $i$, $1\le i\le3$, and put
\begin{equation*}
 \Delta=\sigma_1\sigma_2-\sigma_3=(a+b)(a+c)(b+c),\qquad
 \delta=\Delta/(abc)\,.
\end{equation*}
We use $\delta$ only as a rational function. On restricting $\Delta_Y$ to a fixed point with tangent weights $a,b,c$, we obtain $\Delta$. In particular, $\Delta$ vanishes there exactly when two weights sum to zero.

Say that the bound holds through $d$ on $Y$ if it holds for every list of total index at most $d$ and every choice of equivariant lines. For equivariant lines $A,B$ put
\begin{equation}\label{eq:bilinear}
 \mathcal B_Y(A,B)=\int_Y\Delta_Y^3 c_1^T(A)c_1^T(B),\qquad
 f_Y(A)=T^Y_{44}(A,A).
\end{equation}
For a series $g$ and a positive integer $N$ let $[g]_N=([q^n]g)_{1\le n\le N}$, and for a space of series use the same notation for its image. A pair of tangent weights always refers to two different positions in the list of three weights. Two zero weights count as a pair.

\begin{theorem}\label{th:allcriteria}
Let $Y$ be a smooth complex quasi-projective threefold with a torus action and projective fixed locus. The following conditions are equivalent.
\begin{enumerate}
\item The filtered bound holds for all lists and all choices of equivariant lines.
\item The bound holds through total index eight.
\item For every equivariant line bundle $A$ on $Y$, one has $f_Y(A)\in F_T\otimes_\Q\cV_{12}^+$.
\item For every such $A$, one has $[f_Y(A)]_{85}\in[F_T\otimes_\Q\cV_{12}^+]_{85}$.
\item One has $\mathcal B_Y(A,B)=0$ for all equivariant line bundles $A,B$ on $Y$.
\item At every point of $Y^T$ two tangent weights sum to zero.
\end{enumerate}
When these conditions hold, every list satisfies
\begin{equation*}
 C_{Y,\kk}(\EE)\in\mathfrak k_1(Y)\cV_w^{[1]}+\mathfrak k_2(Y)\cV_w^{[2]}\,.
\end{equation*}
Otherwise there exists an equivariant line bundle $A$ such that for all but at most two integers $h$,
\begin{equation*}
 [f_Y(A^{\otimes h})]_{250}\notin [F_T\otimes_\Q\cV_{15}^+]_{250}\,.
\end{equation*}
\end{theorem}

Thus one index pair, $(4,4)$, suffices when the common line bundle varies. Section~\ref{sec:geom} gives a finite choice of lines and a test using forty coefficients of a second difference. For the individual weight-twelve test in (4), every vector of length $84$ lies in the truncated space.

\subsection{The first failure}
If the tangent condition fails, the least total index of a violation is six, seven or eight. We first give the uniform bound and two families of counterexamples.

\begin{theorem}\label{thm:range}
For $D\le5$, every $Y$ and $\EE$ above satisfy
\begin{equation*}
 C_{Y,\kk}(\EE)\in
 \mathfrak k_1(Y)\cV_w^{[1]}+\mathfrak k_2(Y)\cV_w^{[2]} \,.
\end{equation*}
One may append arbitrarily many zero indices, with the corresponding increase in $w$.
\end{theorem}

For a smooth projective surface $S$ and a line bundle $M$ on $S$, write $\Tot_S(M)$ for its total space and $K_S$ for the canonical bundle of $S$.

\begin{theorem}\label{th:negative}
Let $Y=\C^3$ with its full coordinate torus, or $Y=\Tot_S(K_S)$ for a smooth projective toric surface $S$, with the canonical lift of its dense torus and independent fiber scaling. For every pair of equivariant line bundles $L,M$ and each $(i,j)=(2,4),(3,3)$,
\begin{equation*}
 T^Y_{ij}(L,M)\notin F_T\otimes_\Q\cV_{15}^+ \,.
\end{equation*}
\end{theorem}

Here $w=10$. Taking $L=M=\OO_Y$ with the trivial linearization disproves the weight bound in~\cite[Conjecture~3]{O}. The argument leaves membership in the union over all weights undecided.

For an equivariant line bundle $A$ on $Y$ define
\begin{equation}\label{eq:obstructionnumbers}
 I_3(Y)=\int_Y\Delta_Y^3,\qquad
 J_Y(A)=\int_Y\Delta_Y^3 c_1^T(A)\,.
\end{equation}

\begin{theorem}\label{th:lowcriteria}
For every threefold in our setting, the following criteria hold.
\begin{enumerate}
\item The bound holds through six if and only if $I_3(Y)=0$. If $I_3(Y)\ne0$, $T^Y_{24}(L,M)$ and $T^Y_{33}(L,M)$ both lie outside $F_T\otimes_\Q\cV_{15}^+$ for every $L,M$.
\item The bound holds through seven if and only if $J_Y(A)=0$ for every equivariant line bundle $A$. If $J_Y(A)\ne0$, then for all but at most one integer $h$,
\begin{equation*}
 T^Y_{34}(A^{\otimes h},A^{\otimes h})\notin F_T\otimes_\Q\cV_{15}^+\,.
\end{equation*}
\end{enumerate}
In either criterion it suffices to test all pairs up to the stated total index, using the same line bundle at both insertions and varying it over all equivariant lines.
\end{theorem}

For example, the first failure occurs at seven on the product of an elliptic curve with $\C^2$ acted on by the two coordinate scalings of $\C^2$. On the total space of \emph{any} equivariant line bundle over a smooth projective toric surface, with independent fiber scaling and the full base torus, the bound fails by seven. Section~\ref{sec:examples} gives examples attaining eight both on a projective threefold and on a toric threefold.

\subsection{Outline}
Okounkov~\cite[\S3.4]{O} suggested a reduction to affine space. Section~\ref{sec:global} establishes this reduction by expressing the connected series as one integral. We use Nesterov's wall-crossing formula~\cite{N} and Petersen's blowup relations~\cite{P}. We also show how to recover the affine series from the three fixed points on the local projective plane.

Section~\ref{sec:low} expands the reduced vertex in powers of the product of the three pair sums. A hook calculation gives the constant term. Appendix~\ref{app:normal} computes the first variation by keeping both strip widths in a residue calculation. These two coefficients suffice for Theorem~\ref{thm:range}.

Sections~\ref{sec:vertex} and~\ref{sec:paths} give a finite calculation with plane partitions. It detects the first term beyond the two coefficients just described. In Section~\ref{sec:geom} we identify its geometric multiplier, prove Theorems~\ref{th:lowcriteria} and~\ref{th:negative}, and recover $\mathcal B_Y$ by taking second differences. The proof of Theorem~\ref{th:allcriteria} then rests on expressing differences of equivariant point classes in terms of divisors and characters. Section~\ref{sec:examples} treats examples and gives a test using toric divisors. Appendix~\ref{sec:positive} shows why one positive index alone cannot produce the obstruction when the tangent weights sum to zero.

\section{A universal integral for the connected series}\label{sec:global}

This section reduces the connected series to a single integral over $Y$. We first express each coefficient as a polynomial in equivariant characteristic numbers. Additivity under disjoint unions then singles out the linear part of that polynomial. Finally, evaluation on affine space determines its integrand.

\subsection{Characteristic numbers and configuration spaces}
Write $\lambda_i=c_1^T(E_i)$ for $1\le i\le r$. For a polynomial $R$ in $3+r$ variables over $\Q$ define the equivariant characteristic number
\begin{equation}\label{eq:nums}
 I_R(Y,\EE)=\int_Y R(c_1,c_2,c_3,\lambda_1,\ldots,\lambda_r).
\end{equation}

We use the ordered Fulton--MacPherson space $Y[b]$ of $b\ge1$ points, with its proper map to $Y^b$. For $1\le j\le b$ let $\operatorname{ev}_j$ be projection to the $j$th copy of $Y$ after this map. For $I\subseteq\{1,\ldots,b\}$ of size at least two, let $D_I$ be the boundary divisor over the diagonal where the points indexed by $I$ coincide. Since $Y[b]\to Y^b$ is proper, its fixed locus is proper over $(Y^T)^b$.

\begin{lemma}\label{lem:fm}
Let $A$ be a polynomial in the boundary classes $D_I$ and the pullbacks of the classes $c_i$ and $\lambda_j$ under the evaluation maps. Then $\int_{Y[b]} A$ is a polynomial in finitely many numbers~\eqref{eq:nums}, with coefficients depending only on $b$ and $A$.
\end{lemma}
\begin{proof}
Push the integrand to $Y^b$ before localizing. In the construction by successive blowups, the diagonal for $I$ has normal bundle pulled back from $(TY)^{\oplus(|I|-1)}$ before any blowups. Its Chern polynomial may be chosen with the diagonal class as constant term and the other coefficients pulled back from a factor indexed by $I$. Blow up larger subsets first, using the successive weight chambers of~\cite[\S3]{P}. By~\cite[Lemmas~2.1, 3.1 and Theorem~3.3(ii)]{P}, the exceptional class $E$ at a center of codimension $c$ satisfies a monic degree-$c$ relation with coefficients in the earlier boundary classes, diagonal classes and tangent Chern classes. Indeed, the Chern polynomial of the proper transform is obtained by shifting its variable by the exceptional classes for the larger sets containing $I$. The relative construction in~\cite[\S1.1]{P} gives these identities on smooth approximations to the torus classifying space, hence equivariantly.

Reverse the blowups one by one. Earlier boundary divisors pull back since the new center is contained in none of them. Reduce powers of $E$ to exponents below $c$. If $\pi$ is the blowup, $i$ the inclusion of its center, $p$ the projection of its exceptional divisor and $\xi$ the hyperplane class on that projective bundle, then
\[
 \pi_*E^k=i_*p_*((-\xi)^{k-1})=0\qquad(1\le k<c)
\]
by the projective bundle formula, while $\pi_*1=1$. These proper pushforwards commute with localized integration. We are left with classes on the factors of $Y^b$ and products of diagonals.

Express each multiple diagonal as a transverse intersection of pair diagonals along a tree. In the resulting graph, the vertices are the $b$ factors, and each edge identifies a pair of coordinates. Impose a spanning tree of each connected component first. Every remaining edge restricts to the self-intersection of the diagonal in $Y\times Y$ and gives $c_3(TY)$. Integration on the product of the resulting copies of $Y$ now gives products of~\eqref{eq:nums}. This step uses no hypothesis on the odd cohomology of $Y$.
\end{proof}

\subsection{From moments to a single integral}
For fixed $\kk$ and $\EE$ let $\mathcal Z_Y$ be the series inside the logarithm in~\eqref{eq:def}. We call its coefficients in the markers the unnormalized moments.

\begin{lemma}\label{lem:univ}
For fixed $n>0$ and $\kk$ there is a polynomial $R$ depending only on $n,\kk$ such that $[q^n]C_{Y,\kk}(\EE)=I_R(Y,\EE)$.
\end{lemma}
\begin{proof}
We first show that each coefficient in the markers of $[q^n]\mathcal Z_Y$ is a universal polynomial in finitely many numbers~\eqref{eq:nums}, valid also on finite disjoint unions of copies of $Y$.

Let $\mathcal I$ denote the universal ideal on $Y\times\Hilb^n(Y)$ and $\pi_1,\pi_2$ the projections. For $j\ge3$ and $\gamma\in H_T^*(Y,\Q)$ use the descendent convention of~\cite[\S3.1]{N},
\[
 \tau_j(\gamma)=(\pi_2)_*(\ch_j(\mathcal I)\,\pi_1^*\gamma).
\]
In positive degrees the Chern character of $\mathcal I$ is the negative of that of the universal quotient. The universal subscheme has codimension three and is finite and flat over the Hilbert scheme. Thus the positive components below degree three vanish, and the pushforward has proper support. Write $\operatorname{td}(TY)$ for the Todd class and $[\,\cdot\,]_a$ for the part of complex degree $a$. Relative Riemann--Roch gives
\begin{equation*}
 \ch_k(E_i^{[n]})=-\sum_{j=3}^{k+3}
 \tau_j\left([\mathrm{e}^{\lambda_i}\operatorname{td}(TY)]_{k+3-j}\right)\,.
\end{equation*}
Fix a term in the resulting expansion, with insertions $\tau_{j_i}(\gamma_i)$ indexed by a subset of $\{1,\ldots,r\}$. Nesterov's wall-crossing formula~\cite[Corollary~5.2 and \S10.7]{N} expresses the integral as a sum over $b\ge1$, ordered decompositions of $n$ into $b$ positive lengths and assignments of the insertion labels to the $b$ marks. Each summand is an integral on $Y[b]$ divided by $b!$. At this end of the wall crossing the residual subscheme has length zero. The ideal is the structure sheaf and its trace-free endomorphism complex vanishes. The relative obstruction theory in~\cite[Proposition~2.5 and (4)]{N} therefore leaves the ordinary fundamental class of the smooth space $Y[b]$.

At mark $\ell$ put $\psi_\ell=\sum_{I\ni\ell}D_I$, summing over the boundary divisors above, as in~\cite[\S3.2]{N}. Write $m$ for its length and $J$ for its set of insertion labels. Let $\mathcal J_{m,J}(u_1,u_2,u_3)$ be the virtual integral of $\prod_{i\in J}\tau_{j_i}(1)$ on $\Hilb^m(\C^3)$ for independent tangent weights $u_1,u_2,u_3$. For an auxiliary variable $z$ let $[\,\cdot\,]_{z\ge0}$ retain the polynomial part at infinity. Writing $x_1,x_2,x_3$ for the roots of $\operatorname{ev}_\ell^*TY$, the factor at this mark is, by~\cite[Proposition~4.1 and Theorem~5.1]{N},
\[
 \left.
 \left[\prod_{\nu=1}^3(z+x_\nu)\,
 \mathcal J_{m,J}(z+x_1,z+x_2,z+x_3)\right]_{z\ge0}
 \right|_{z=-\psi_\ell}\ \prod_{i\in J}\operatorname{ev}_\ell^*\gamma_i .
\]
We explain why this expression is a polynomial of the type covered by Lemma~\ref{lem:fm}. Compose Hilbert--Chow with the map $\operatorname{Sym}^m\C^3\to(\operatorname{Sym}^m\C)^3$ recording the three coordinate multisets. Here $\operatorname{Sym}^m$ denotes the $m$th symmetric product. The map of symmetric products is finite, since each coordinate satisfies a monic polynomial over the target ring. The composite is proper and the target is an affine representation with weights $ku_i$ for $1\le k\le m$, $1\le i\le3$. Pushing the inserted virtual class to this representation and then localizing divides a polynomial by its Euler class $\prod_{i,k}ku_i$. Consequently $\mathcal J_{m,J}$ is a Laurent polynomial, symmetric by permutation of the axes. After the shift, negative powers are expanded as
\[
 (z+x)^{-a}=\sum_{\nu\ge0}\binom{-a}{\nu}x^\nu z^{-a-\nu}\qquad(a>0).
\]
Only finitely many terms can enter the polynomial part. Symmetry expresses their coefficients in the tangent Chern classes. In particular there are no additional equivariant parameters in the universal polynomial. Lemma~\ref{lem:fm} now applies to the product over the marks.
This reasoning also applies to any finite disjoint union of copies of $Y$. Explicitly, the ordered configuration space splits according to the components assigned to its marks. The blowups are products on each piece since cross-component diagonals are empty. If the respective components receive $b_i$ marks with $\sum_i b_i=b$, interleaving the ordered lists gives $b!/\prod b_i!$, exactly the conversion of the ordered factorials in~\cite[Corollary~5.2]{N}. Distributing the labels and lengths gives the same wall-crossing formula by multiplication. The diagonal calculation then sums the common component of each tree independently. Thus the polynomial uses the total numbers of the union, with the same coefficients for any number of copies.

Expanding the logarithm at degree $n>0$ gives a universal polynomial $F$ in a finite vector $\mathbf I$ of the numbers~\eqref{eq:nums}. On a disjoint union the marked partition functions multiply, so the connected series add. Thus $F(m\mathbf I)=mF(\mathbf I)$ for every positive integer $m$. This is an identity of polynomials in $m$ over $F_T$. Its linear coefficient shows that $F(\mathbf I)$ is the value of the linear part of $F$ at $\mathbf I$. By linearity of integration the resulting linear combination is a single $I_R(Y,\EE)$. No independence of the characteristic numbers is required.
\end{proof}

\subsection{The reduced affine vertex}
For independent tangent weights $x,y,z$ define the reduced vertex $P_\kk$ by

\[
 C_{\C^3,\kk}=\delta(x,y,z)P_\kk(x,y,z).
\]
A plane partition $\pi$ is a finite order ideal in $\Z_{\ge0}^3$ for the coordinatewise order. Its boxes index the standard monomials in the quotient by a torus-fixed ideal on $\C^3$. Write $|\pi|$ for their number and $w_\pi$ for the inverse Euler class of the virtual tangent character at this ideal. At height $p\ge0$ let $d_{i,p}$ count the boxes $(u,v,p)$ of content $i=u-v$, and put $e_{i,p}=d_{i,p}-d_{i,p+1}$. Write $\operatorname{ord}_{x+y=0}$ for the order of vanishing at the generic point of the plane $x+y=0$. By~\cite[\S4.4, proof of Lemma~4, (12)]{M2},
\begin{equation}\label{eq:order}
 \operatorname{ord}_{x+y=0}w_\pi
   =\frac12\sum_{p\ge0,\ i\in\Z}(e_{i,p}-e_{i+1,p})^2 .
\end{equation}
Indeed, the cited constant term is the signed multiplicity of the weights that vanish on this plane. Each contributes the negative of its multiplicity to the order of the inverse Euler class. Passing from function weights to their negatives, the tangent weights, leaves the order unchanged.

For a symmetric polynomial in three variables, evaluation on $TY$ means substitution of its equivariant tangent roots. Use the same convention coefficientwise for $P_\kk(TY)$. Let $\jj=(j_1,\ldots,j_r)$, with $\kk-\jj$ interpreted componentwise.

\begin{proposition}\label{prop:univ}
Every $q$-coefficient of $P_\kk$ is a symmetric homogeneous polynomial of degree $D$ in $x,y,z$. For every $Y,\kk,\EE$ of Section~1 one has
\begin{equation}\label{eq:integral}
 C_{Y,\kk}(\EE)=
 \int_Y\Delta_Y
 \sum_{0\le j_i\le k_i}
 \left(\prod_i\frac{\lambda_i^{j_i}}{j_i!}\right)P_{\kk-\jj}(TY)\,.
\end{equation}
\end{proposition}
\begin{proof}

For a nonempty $\pi$ at least one finitely supported sequence $e_{\bullet,p}$ is nonzero. Its successive differences sum to zero and include at least two nonzero integers. Thus~\eqref{eq:order} gives positive order. The insertions are polynomial, so taking the marked logarithm preserves vanishing along $x+y=0$ in each positive $q$-degree.

Lemma~\ref{lem:univ} expresses $[q^n]C_{\C^3,\kk}$ for $n>0$ as an integral on $\C^3$. Localization at the origin therefore makes $xyz\,[q^n]C_{\C^3,\kk}$ a symmetric polynomial, homogeneous of degree $D+3$ by virtual dimension zero. By symmetry all three distinct linear factors $x+y,y+z,z+x$ divide it. Dividing by their product proves polynomiality of the reduced vertex. The constant term is zero.

Apply Lemma~\ref{lem:univ} at each degree to $Y=\C^3$ with independent tangent weights $x,y,z$. Introduce an auxiliary torus $(\C^\times)^r$ acting trivially on the space and through its $i$th coordinate on $E_i$, so the fiber weights $\lambda_i$ are independent. The integral of the universal polynomial is its value divided by $xyz$. Thus the affine answer multiplied by $xyz$ determines that polynomial uniquely, since the elementary symmetric functions of $x,y,z$ and the $\lambda_i$ are algebraically independent.

At the affine vertex, tensoring by the $i$th character multiplies the tautological Chern character by $\mathrm{e}^{\lambda_i}$. Taking its component of degree $k_i$ gives a sum of the untwisted insertions of indices $k_i-j_i$ with coefficients $\lambda_i^{j_i}/j_i!$. The connected coefficient is multilinear in the insertions, since each marker occurs exactly once. Using $xyz\,\delta=\Delta$ identifies the universal polynomial with the integrand in~\eqref{eq:integral}.
\end{proof}

\subsection{Recovering the vertex from the local plane}\label{sec:plane}

Let $Y_0=\Tot_{\PP^2}(K_{\PP^2})$. The standard two-dimensional torus on $\PP^2$ acts by its canonical lift and an additional copy of $\C^\times$ scales the fibers. Let $x,y$ be the tangent weights of the base at $[1:0:0]$ and $u$ the tangent weight of the additional scaling. For affine three-space use $x,y,z$ for the three independent tangent weights.
\begin{proposition}\label{thm:equiv}
Fix any integer $D_0\ge0$. The following assertions are equivalent when required for all nonempty lists with $D\le D_0$.
\begin{enumerate}
\item $C_{Y_0,\kk}$ belongs to $\Q(x,y,u)\otimes_\Q\cV_w^+$ for the two independent base weights $x,y$ and the fiber parameter $u$.
\item $C_{\C^3,\kk}$ belongs to $\Q(x,y,z)\otimes_\Q\cV_w^+$ for independent tangent weights $x,y,z$.
\item For every $Y$ as above and all $\EE$, the series $C_{Y,\kk}(\EE)$ belongs to the space in~\eqref{eq:filter}.
\end{enumerate}
In the first assertion it suffices, for each $\kk$, to test the $D+7$ one-dimensional base actions with $(x,y)=(t,bt)$ for the integers $2\le b\le D+8$, keeping $u$ independent. Here $t$ is the parameter of the base subtorus and the coefficient field for each test is $\Q(t,u)$.
\end{proposition}

\begin{proof}
The local projective plane $Y_0$ has three fixed points. In the order $[1:0:0]$, $[0:1:0]$, $[0:0:1]$ their tangent triples are
\begin{align*}
 v_0&=(x,y,u-x-y),\\
 v_1&=(-x,y-x,u+2x-y),\\
 v_2&=(x-y,-y,u-x+2y)\,.
\end{align*}
The third entry is $u$ minus the sum of the first two. For any symmetric polynomial $P$ let $\mathcal L(P)$ be the sum below, extending the map coefficientwise to series. Applying ordinary localization to~\eqref{eq:integral} for trivial lines gives
\begin{equation}\label{eq:map}
 C_{Y_0,\kk}=\mathcal L(P_\kk),\qquad
 \mathcal L(P)=\sum_{i=0}^2\delta(v_i)P(v_i)\,.
\end{equation}

We claim that $\mathcal L$ is injective on symmetric polynomials over $\Q$. Suppose $\mathcal L(P)=0$ with $P\ne0$. Factor the largest power of $\sigma_1$ from $P$, say $P=\sigma_1^j R$. Since $\sigma_1(v_i)=u$, we also have $\mathcal L(R)=0$. Set $u=0$ in the rational function field over $\Q(x,y)$. All three denominators are nonzero there and each $\delta$ is $-1$. Write
$f(x,y)=R(x,y,-x-y)$, which is nonzero by the choice of $j$. Thus
\begin{equation}\label{eq:f}
 f(x,y)+f(-x,y-x)+f(x-y,-y)=0 \,.
\end{equation}
Clear denominators and divide by the common divisor of the coefficients of $f$. The resulting integral polynomial still satisfies~\eqref{eq:f}. It also satisfies
$f(-x-y,y)=f(x,y)=f(x,-x-y)$ by symmetry of $R$. Modulo two, the second and third terms of~\eqref{eq:f} are $f(x,x+y)$ and $f(x+y,y)$, both equal to $f(x,y)$ by these symmetries. Hence $3f=0$ modulo two, contradicting primitivity.

For a fixed list take a rational basis of the homogeneous symmetric polynomials of degree $D$. Its images under $\mathcal L$ are linearly independent. Given a finite presentation in (1), extend the rational coordinate functionals dual to these images to the span of the images and the coefficients in that presentation. Applying them coefficientwise to~\eqref{eq:map} shows that all scalar series in the basis expansion of $P_\kk$ belong to $\cV_w^+$. The same argument with the basis itself shows that (2) is equivalent to this statement, since division by $\delta$ preserves the field span.

For the slope test, multiply~\eqref{eq:map} by
\begin{equation*}
 xy(x-y)(u-x-y)(u+2x-y)(u-x+2y)\,.
\end{equation*}
Each summand becomes a polynomial, homogeneous of degree $D+6$ in $x,y,u$ coefficientwise in $q$. At $x=t$, $y=bt$ the degree in $b$ is at most $D+6$. None of the displayed factors vanishes identically for the stated slopes. For each such subtorus the fixed points on $Y_0$ are still the three coordinate points. Formula~\eqref{eq:integral} for the smaller torus followed by localization on $Y_0$ thus gives precisely the specialization of~\eqref{eq:map}. This argument also covers slopes for which the fixed locus on the Hilbert scheme is positive-dimensional. Interpolating from $D+7$ values of $b$ preserves the field span. Substituting $t=x$, $b=y/x$ and dividing by the displayed product recovers assertion~1.

Assume (2) for every list of total index at most $D_0$. Applying it to each shifted list shows that for $D\le D_0$ every scalar coefficient of $P_{\kk-\jj}$ belongs to $\cV_{w-\sum_i j_i}^+$. Each geometric integral in~\eqref{eq:integral} belongs to $\mathfrak k_1(Y)$, giving the third assertion by~\eqref{eq:filter}. Conversely the third assertion specializes to the first by taking $Y=Y_0$ and all lines trivial, since $\mathfrak k_1(Y_0)\subseteq\Q(x,y,u)$.
\end{proof}

\section{The pair-sum restriction}\label{sec:low}

From now on $a,b,c$ denote the weights of the coordinate functions unless otherwise specified. Thus the reduced vertex in these variables is
\[
 \widehat P_\kk(a,b,c)=P_\kk(-a,-b,-c)=(-1)^D P_\kk(a,b,c).
\]
We continue to evaluate $\sigma_i,\Delta,\delta$ in the current weights. Unless otherwise specified, coefficients in the $\sigma_i$ refer to the three independent generators $\sigma_1,\sigma_2,\sigma_3$. Our first aim is to show that one odd $q$-zeta factor or one of its derivatives suffices on $a+b=0$. The remainder will be divisible by $\Delta$. The factor $\Delta_Y$ already present in~\eqref{eq:integral} then gives the power $\Delta_Y^2$ required for the two-factor terms in Theorem~\ref{thm:range}.

For $s\ge1$ let $L_s=\sum_{m,h\ge1}h^{s-1}q^{mh}$. For odd $s\ge3$ these Lambert series and their derivatives give the same filtered spans as $Z(s)$ and its derivatives. In fact for $v\ge1$ the binomial expansion gives
\begin{equation}\label{eq:triangular}
 [x^n]\frac{x^v(1+x)}{(1-x)^{2v+1}}
 =\frac{2n^2}{(2v)!}\prod_{j=1}^{v-1}(n^2-j^2)
 \qquad(n\ge1)\,.
\end{equation}
The right-hand side is triangular in $n^2,n^4,\ldots,n^{2v}$ with nonzero leading coefficient. Summing after substituting $x=q^h$ and applying $\D^j$ gives a triangular change between $\D^j Z(2v+1)$ and the series $\D^j L_{2t+1}$ for $1\le t\le v$. Assigning weight $2t+1+j$ to the latter shows that both changes preserve the filtration and the number of factors.

\subsection{The first-order contribution}
We compute the leading term along $a+b=0$ and record the factors needed for the next order. Let $A,B,C$ be the multiplicative characters with function weights $a,b,c$ in the character ring. Put $\rho=(ABC)^{-1}$ and let $*$ invert characters. Let $Q=\sum_{(u,v,l)\in\pi}A^uB^vC^l$ be the character of the quotient. By~\cite[\S4, (8), (11)]{M}, the virtual tangent character is
\[
 V=Q-\rho Q^*-(1-A^{-1})(1-B^{-1})(1-C^{-1})QQ^* .
\]
A monomial of additive weight $v$ and signed multiplicity $\nu$ contributes $v^{-\nu}$ to $w_\pi$ after collecting terms. The constant monomial has multiplicity zero, as also follows from the diagonal cancellation proved in Lemma~\ref{lem:sign}. We call $(-1)^{|\pi|}w_\pi$ the signed weight.

Order one in~\eqref{eq:order} requires a single nonzero sequence $e_{\bullet,p}$. Its two nonzero differences are $1$ and $-1$, so it is the indicator of a finite interval. Since $d_{i,p}=0$ at sufficiently large height and there is only one change, all nonempty levels agree. The interval contains content zero, so this common Young diagram has a single diagonal box. Thus the partition consists of $h=p+1$ identical hooks with arm $j\ge0$, leg $l\ge0$ and size $m=j+l+1$. The horizontal boxes are $(i,0)$ for $0\le i\le j$ and $(0,i)$ for $1\le i\le l$.

\begin{lemma}\label{lem:firstweight}
For this stack put $\varepsilon=a+b$, keeping $a,c$ independent. Then
\[
 [\varepsilon]\big((-1)^{mh}w_\pi\big)=
 \frac{h^2c^2/(m^2a^2)-1}{hc}
 \prod_{\substack{-l\le i\le j\\i\ne0}}\frac{ia+hc}{ia}.
\]
\end{lemma}
\begin{proof}
Let $Q_0=1+\sum_{i=1}^jA^i+\sum_{i=1}^l B^i$ and $S_h=\sum_{p=0}^{h-1}C^p$. Write $\beta=(1-A^{-1})(1-B^{-1})$ and $U_0=Q_0-\beta Q_0Q_0^*$. Substitution of $Q=Q_0S_h$ gives $V=U_0S_h-\rho U_0^* S_h^*$, since $(1-C^{-1})S_hS_h^*=S_h-C^{-1}S_h^*$. The sum of the multiplicities in $U_0$ is $m$, so distributing the sign $(-1)^{mh}$ over its monomials assigns a weight $v$ of $U_0$ the factor
\[
 \mathcal B_h(v,\varepsilon;c)=\prod_{p=1}^h\frac{v+pc+\varepsilon}{v+(p-1)c}
\]
raised to its signed multiplicity.

Set $E=AB$ and expand in $A,E$. The coefficient of $A^0$ in $U_0$ is $-E^{-1}$. Indeed,
\[
 1-\beta Q_0^*=A^{-j-1}(1-B^{-1})+B^{-l-1}(1-A^{-1})+E^{-1},
\]
and after multiplication by $Q_0$ the three terms contribute $-E^{-1},-E^{-1},E^{-1}$. This part gives
\[
 \mathcal B_h(-\varepsilon,\varepsilon;c)^{-1}
 =-\frac{\varepsilon}{hc}\prod_{p=1}^{h-1}\left(1-\frac{\varepsilon}{pc}\right).
\]
For all other terms set $E=1$. Then $Q_0$ specializes to $P=\sum_{i=-l}^j A^i$, and $(2-A-A^{-1})PP^*=2-A^m-A^{-m}$. Thus $U_0$ becomes $P-2+A^m+A^{-m}$. Each nonconstant monomial $A^i$ gives $(ia+hc)/(ia)$ by telescoping. The factors for $\pm m$ multiply to $1-h^2c^2/(ma)^2$, proving the formula.
\end{proof}

\begin{lemma}\label{lem:hooks}
All coefficients in $a,c$ of $\widehat P_\kk(a,-a,c)$ belong to $\cV_w^{[1]}$.
\end{lemma}
\begin{proof}
Write $b=-a+\varepsilon$ and work over $\Q(a,c)$. Only the stacks just described contribute to first order. For a stack of height $h$ write $t=hc/a$. Dividing the first-order coefficient in Lemma~\ref{lem:firstweight} by $[\varepsilon]\delta=1/c-c/a^2$ gives
\begin{equation*}
 \frac{a^2-h^2c^2/m^2}{h(c^2-a^2)}
 \binom{j+t}{j}\binom{l-t}{l}\,.
\end{equation*}
The positive and negative indices give the two binomial coefficients. Write the marked partition function as $1+Z_+$, where $Z_+$ collects all nonempty partitions. Each power $Z_+^i$ with $i\ge2$ in the logarithm is divisible by $\varepsilon^2$ and hence disappears after division and restriction.

For each insertion label $i$ introduce a variable $z_i$. The exponential of a box weight times $z_i$ generates its contributions to the Chern characters, with $[z_i^{k_i}]$ selecting the desired index. Set $X_i=az_i$ and $X=\sum_i X_i$. On the hook the horizontal weights run from $-la$ to $ja$ in steps of $a$, and each layer adds a multiple of $c$. The resulting character for one label is
\begin{equation*}
 \mathrm{e}^{jX_i}\frac{1-\mathrm{e}^{-mX_i}}{1-\mathrm{e}^{-X_i}}\,
 \frac{\mathrm{e}^{tX_i}-1}{\mathrm{e}^{cz_i}-1}\,.
\end{equation*}

To sum over the arms, regard $t,X$ as indeterminates and put
\[
 f_{m,t}(X)=\frac1m\sum_{\substack{j,l\ge0\\j+l=m-1}}
       \binom{j+t}{j}\binom{l-t}{l}\mathrm{e}^{jX}.
\]
Each coefficient of $f_{m,t}$ extends to a polynomial in $m,t$. With this extension,
\[
 f_{-m,-t}(X)=f_{t,m}(X)=\mathrm{e}^{(t-m)X}f_{m,t}(X).
\]
Expanding in $\mathrm{e}^X-1$ and using Vandermonde convolution gives
\begin{equation*}
 f_{m,t}(X)=\sum_{i\ge0}
 \frac{\prod_{\nu=1}^i(m-\nu)(t+\nu)}{i!(i+1)!}(\mathrm{e}^X-1)^i\,.
\end{equation*}
Indeed, inserting $\binom ji$ into the defining sum before division by $m$ gives $\binom{t+i}{i}\binom{m}{i+1}$, obtained by extracting the coefficient of $y^{m-1-i}$ in $\binom{t+i}{i}(1-y)^{-t-i-1}(1-y)^{t-1}$. The formula extends $f_{m,t}$ coefficientwise as a polynomial in $m,t$ and gives $f_{-m,-t}=f_{t,m}$. For positive integers $m,t$, rewriting the binomials in factorials with $j=m-1-l$ gives
\begin{equation*}
 \mathrm{e}^{-(m-1)X} f_{m,t}(X)=
 \sum_{0\le l<\min(m,t)}
 \frac{(-1)^l(m+t-1-l)!\,\mathrm{e}^{-lX}}{mt\,l!(m-1-l)!(t-1-l)!}\,.
\end{equation*}
The right side is symmetric in $m,t$. Multiplying by the exponentials and continuing each coefficient polynomially gives $f_{t,m}=\mathrm{e}^{(t-m)X}f_{m,t}$.

Define the auxiliary series
\begin{equation*}
 R(m,t)=\frac{m^2-t^2}{mt} f_{m,t}(X)
 \prod_i(1-\mathrm{e}^{-mX_i})(\mathrm{e}^{tX_i}-1)\,.
\end{equation*}
By the two identities for $f_{m,t}$, interchanging $m,t$ multiplies the product by $\mathrm{e}^{(m-t)X}$, which cancels the exponential from $f_{t,m}$, and reverses the prefactor. Simultaneous negation also multiplies the product by $\mathrm{e}^{(m-t)X}$, replaces $f_{m,t}$ by $f_{t,m}$ and preserves the prefactor. Thus $R$ is antisymmetric under interchange and even under simultaneous negation. Summing the hook weights times the characters over all arms introduces the factor $m f_{m,t}(X)$. The series whose coefficient of $\prod_i z_i^{k_i}$ is $\widehat P_\kk(a,-a,c)$ is therefore
\begin{equation*}
 \frac{ac}{c^2-a^2}\sum_{m,h>0}q^{mh}
 \frac{R(m,hc/a)}{\prod_i(1-\mathrm{e}^{-X_i})(\mathrm{e}^{cz_i}-1)} \,.
\end{equation*}
Each factor $(1-\mathrm{e}^{-mX_i})(\mathrm{e}^{tX_i}-1)$ is divisible by $mtX_i^2$, so $R$ has polynomial coefficients and the quotient in the display is a power series. Fix total degree $N$ in the $X_i$ in $R$. A monomial $m^A t^B$ from the product has $A,B\ge r$ and degree $A+B$ in the $X_i$. The term indexed by $i$ in $f_{m,t}$ requires $A+B+i\le N$ and increases each exponent by at most $i$. Multiplication by $m/t-t/m$ therefore puts both exponents between $r-1$ and $N-r+1$. The two symmetries pair the monomials as $m^\alpha t^\beta-m^\beta t^\alpha$ with $\beta>\alpha$ of the same parity. Substituting $t=hc/a$ and interchanging $m,h$ in the second sum gives
\begin{equation*}
 \big((c/a)^\beta-(c/a)^\alpha\big)\D^\alpha L_{\beta-\alpha+1}\,.
\end{equation*}
Only $N\le D+2r$ enters the required coefficient because the denominator removes two powers of each $z_i$. The weight is $\beta+1\le D+r+2$. It follows that $\widehat P_\kk(a,-a,c)$ lies in the $\Q(a,c)$-span of $\cV_w^{[1]}$. By Proposition~\ref{prop:univ} this series is polynomial in $a,c$ coefficientwise. Extend the coordinate functionals dual to the degree-$D$ monomials to the rational span of those monomials and the finitely many rational prefactors above. Applying them coefficientwise gives the result.
\end{proof}

\subsection{The first coefficient off the plane}
The symmetric polynomial ring is freely generated by $\sigma_1,\sigma_2,\Delta$, since $\sigma_3=\sigma_1\sigma_2-\Delta$. Suppressing the list $\kk$, write
\begin{equation}\label{eq:twojets}
 \widehat P_\kk=H_0(\sigma_1,\sigma_2)+\Delta H_1(\sigma_1,\sigma_2)
          +\Delta^2 H_{\ge2}(\sigma_1,\sigma_2,\Delta)\,.
\end{equation}
On the plane $b=-a$ this gives $H_0(c,-a^2)=\widehat P_\kk(a,-a,c)$. Thus all coefficients of $H_0$ belong to $\cV_w^{[1]}$. The polynomial $H_1$ is homogeneous of degree $D-3$ in the weights and vanishes for $D<3$.
\begin{proposition}\label{prop:normal}
For every list, each coefficient of $H_1$ lies in $\cV_w^{[1]}+\cV_w^{[2]}$.
\end{proposition}

To recover $H_1$ take the symmetric variation
\begin{equation*}
 (a,b,c)=(t+s/2,-t+s/2,1),\qquad
 \delta=s\delta_1-s^2/t^2+O(s^3),\qquad \delta_1=1-t^{-2}\,.
\end{equation*}
Let $\mathcal Z$ be the affine partition function inside the logarithm in~\eqref{eq:def}, with trivial lines and these function weights. Write $[G]_\theta=\markall G$ and $B(t)=\big[[s^2]\log\mathcal Z\big]_\theta$. At $s=0$ the values of $(\sigma_1,\sigma_2,\Delta)$ are $(1,-t^2,0)$ and their first derivatives are $(1,1,1-t^2)$. Comparing coefficients in $[\log\mathcal Z]_\theta=\delta\widehat P_\kk$ gives
\begin{equation}\label{eq:jetformula}
 (1-t^2)^2 H_1=-t^2 B(t)-H_0-(1-t^2)(\partial_1 H_0+\partial_2 H_0)\,,
\end{equation}
with the polynomials and their partial derivatives evaluated at $(1,-t^2)$. The coefficients of $H_0$ satisfy Lemma~\ref{lem:hooks}. It thus suffices to bound every coefficient of $t^2 B(t)$. Indeed, division by $(1-t^2)^2$ at the origin uses rational scalars, and homogeneity of degree $D-3$ recovers $H_1$ from $H_1(1,-t^2)$. Appendix~\ref{app:normal} proves the required estimate by evaluating the contributions of one and two strips.

\begin{proof}[Proof of Theorem~\ref{thm:range}]
If $D\le5$, homogeneity excludes $\Delta^2$ in~\eqref{eq:twojets}. By Lemma~\ref{lem:hooks} and Proposition~\ref{prop:normal}, every scalar coefficient of the vertex belongs to $\cV_w^{[1]}+\cV_w^{[2]}$, and we can take all two-factor terms to be multiples of $\Delta$. Changing from function to tangent weights preserves this divisibility. The same argument applies to each shifted list in~\eqref{eq:integral}, which has total index $D-\sum_i j_i$ and weight bound $w-\sum_i j_i$. The additional factor $\Delta_Y$ places the single-factor and two-factor contributions in $\mathfrak k_1(Y)\cV_w^{[1]}$ and $\mathfrak k_2(Y)\cV_w^{[2]}$, respectively.

Appending a zero index replaces $q$ by $q\mathrm{e}^\theta$ in the partition function for a new square-zero marker $\theta$. Taking its coefficient in the logarithm applies $\D$. The product rule preserves the number of factors and raises the bound by one.
\end{proof}

\section{The volume-preserving vertex}\label{sec:vertex}
We next restrict the affine vertex to $a+b+c=0$. Its localization weights simplify on this plane, and its insertions become statistics of diagonal slices. We first work at the generic point of the plane so that no specialization of a vanishing denominator is needed.
\subsection{The vertex sign}
Return to independent function weights $a,b,c$ and the character notation $A,B,C,Q,\rho,V$ of Section~\ref{sec:low}. The virtual tangent character can be written as
\begin{equation}\label{eq:vertex}
 V=U-\rho U^*,\qquad U=Q-(1-A^{-1})(1-B^{-1})QQ^* .
\end{equation}
In fact $\rho(1-A)(1-B)=C^{-1}(1-A^{-1})(1-B^{-1})$, so expanding~\eqref{eq:vertex} recovers the character in Section~\ref{sec:low}.

\begin{lemma}\label{lem:sign}
The restriction of $w_\pi$ to the generic plane $a+b+c=0$ exists and equals $(-1)^{|\pi|}$.
\end{lemma}
\begin{proof}
For $I\subseteq\{1,2,3\}$ let $\boldsymbol{\varepsilon}_I$ be its incidence vector, and order vectors coordinatewise. Call a monomial diagonal if it is of the form $(ABC)^h$ for some $h\in\Z$. These are precisely the monomials whose additive weights vanish identically on the plane. For $h\ge0$ put $\mathbf{d}=(h,h,h)$. The coefficient of $(ABC)^h$ in $V$ is
\begin{equation*}
 \one_{\mathbf{d}\in\pi}-
 \sum_{I\subseteq\{1,2,3\}}(-1)^{|I|}
 \#\{\mathbf{u}\in\pi:\mathbf{u}\ge \mathbf{d}+\boldsymbol{\varepsilon}_I\}\,.
\end{equation*}
Indeed, $-\rho Q^*$ has strictly negative exponents in every coordinate. The contribution of $QQ^*$ for the subset $I$ counts pairs $(\mathbf{u},\mathbf{u}-\mathbf{d}-\boldsymbol{\varepsilon}_I)$ in $\pi^2$. The second box belongs to the order ideal $\pi$ whenever its coordinates are nonnegative. Inclusion--exclusion therefore leaves just the count of $\mathbf{u}=\mathbf{d}$, cancelling the first term. Since $V=-\rho V^*$ exchanges the exponents $h$ and $-1-h$ with opposite multiplicities, the diagonal coefficients vanish for all $h\in\Z$.

By~\eqref{eq:vertex}, the diagonal coefficients of $U$ at $h$ and $-1-h$ are equal. Their total is even, as this involution has no integral fixed point. Each off-diagonal monomial of $U$ with signed multiplicity $m$ and restricted weight $\xi$ contributes the pair of weights $\xi,-\xi$ in $V$ with multiplicities $m,-m$. Here $\xi\ne0$ at the generic point, and the inverse Euler factor is $(-\xi)^m/\xi^m=(-1)^m$. Since the sum of the signed multiplicities of $U$ is $U(1,1,1)=|\pi|$, the claimed sign follows. It agrees with the degree-zero case of~\cite[Theorem 2]{M}.
\end{proof}

\subsection{Restriction before evaluation}
Work coefficientwise in $q$. For a statistic $f$ on plane partitions and an index $i\ge0$ put
\begin{equation*}
 \E f=\frac{\sum_\pi q^{|\pi|}f(\pi)}{\sum_\pi q^{|\pi|}},
 \qquad P_i(\pi)=\sum_{(u,v,l)\in\pi}(au+bv+cl)^i \,,
\end{equation*}
with the zeroth power always one. For $i,j\ge0$ define
\begin{equation}\label{eq:U}
 U_{ij}(a,b,c)=\E(P_i P_j)-(\E P_i)(\E P_j),\qquad a+b+c=0 \,.
\end{equation}
Lemma~\ref{lem:sign} gives $(-q)^{|\pi|}w_\pi=q^{|\pi|}$ on the plane. The character $Q$ gives $\ch_i=P_i/i!$ at $\pi$. Extracting two distinct markers in the logarithm subtracts the product of the means, even when $i=j$. Writing $\OO$ for the equivariantly trivial line on $\C^3$, we see that $U_{ij}$ is the restriction of the scaled two-point series $T^{\C^3}_{ij}(\OO,\OO)$. Each coefficient is a symmetric homogeneous polynomial of degree $i+j$ on the plane, by permutation of the coordinates of $\pi$.

In terms of the reduced vertex, this says
\begin{equation}\label{eq:affcov}
 U_{ij}=-i!j!\,\widehat P_{(i,j)}(a,b,c)\qquad(a+b+c=0)\,.
\end{equation}
Indeed, $\delta=-1$ at the generic point of the plane. Both sides of~\eqref{eq:affcov} are polynomial coefficientwise, so the identity extends to the entire plane. In particular we may evaluate at $p=(1,1,-2)$, where $\Delta^2=4$.

\subsection{Diagonal slices}
We view a partition $\lambda$ as a weakly decreasing sequence of nonnegative integers, eventually zero. Its size is $|\lambda|=\sum_i\lambda_i$ and its length $\ell(\lambda)$ counts its positive parts. Its boxes are $(r,s)$ with $r\ge1$ and $1\le s\le\lambda_r$. In slice formulas $r$ is a row index.

For a box $(u,v,l)$ of $\pi$, set $t=u-v$. In the slice $\lambda_t$, row $r$ records the number of boxes with $\min(u,v)=r-1$. For any integer $t$ put $t_+=\max(t,0)$ and $t_-=\max(-t,0)$. The box in column $s$ has coordinates $(r-1+t_+,r-1+t_-,s-1)$. As $a+b+c=0$, its weight is
\begin{equation}\label{eq:slicebox}
 w_t(r,s)=a t_++b t_-+c(s-r)\,.
\end{equation}
Write $\lambda\succ\mu$ if $\lambda_r\ge\mu_r\ge\lambda_{r+1}$ for all $r$. Equivalently, $\lambda/\mu$ is a horizontal strip, with at most one box in each column. Write $\lambda\prec\mu$ when $\mu\succ\lambda$. Then
\[
 \cdots\prec\lambda_{-1}\prec\lambda_0\succ\lambda_1\succ\cdots .
\]
For instance, along $t\ge0$, decreasing $u$ by one in slice $t+1$ gives $\lambda_{t,r}\ge\lambda_{t+1,r}$, where $\lambda_{t,r}$ denotes part $r$ of $\lambda_t$. Decreasing $v$ by one in row $r+1$ of slice $t$ gives $\lambda_{t+1,r}\ge\lambda_{t,r+1}$. Interchanging $u,v$ proves the inequalities on the other side. Conversely, these inequalities give closure under decreasing either of the first two coordinates whenever possible. Filling each column from $l=0$ gives closure under decreasing the third. Thus chains of this form that are eventually empty in both directions are in bijection with plane partitions. This is the diagonal slicing used in~\cite[\S2.2.12]{OR}.

\subsection{Finite linear functionals}\label{sec:tests}
At total index six, the only term of~\eqref{eq:twojets} beyond the first two is a scalar multiple of $\Delta^2$. To detect it, we test $U_{24}(p)$ and $U_{33}(p)$ against the allowed products. A finite coefficient functional on $\Q[[q]]$ is a map of the form $\Lambda(f)=\sum_{n=0}^N\lambda_n[q^n]f$ with $N\ge0$ and $\lambda_n\in\Q$. The same formula extends it linearly over any coefficient field containing~$\Q$.

Call a pair $(s,j)$ of integers a letter if $s\ge3$ is odd and $j\ge0$. Its series is $B_{s,j}=\D^j Z(s)$. A word $b$ is a nonempty weakly increasing list of letters in lexicographic order. Its length is its number of letters, and we put
\begin{equation*}
 \operatorname{wt}(b)=\sum_{(s,j)\in b}(s+j),\qquad B_b=\prod_{(s,j)\in b} B_{s,j},
\end{equation*}
counting repetitions. For a weight cutoff $w$, arrange all words of weight at most $w$ lexicographically as lists, placing a proper prefix first. Let $N$ be their number plus one. Write $[f]_N=([q^n]f)_{1\le n\le N}$ as a column, and take the word columns in the indicated order in the determinant
\begin{equation}\label{eq:det}
 \mathcal A_w(f)=\det\big(\,([B_b]_N)_b\ \big|\ [f]_N\,\big)\,.
\end{equation}
The first $N-1$ columns span the truncated image of $\cV_w^+$, so $\mathcal A_w$ vanishes on $F_T\otimes_\Q\cV_w^+$. This argument requires no independence of the word columns. Their order fixes the sign of the determinant. For $s=2v+1$ the entries of a letter are
\begin{equation}\label{eq:letter}
 [q^n] B_{s,j}=n^j\sum_{d\mid n}
 \left(\binom{d+v}{2v}+\binom{d+v-1}{2v}\right)\,,
\end{equation}
by the binomial expansion, using zero for an upper index smaller than the lower one. Products use ordinary convolution.

The number of words of weight at most $w$ is the sum of the coefficients of $t^1,\ldots,t^w$ in
\begin{equation*}
 \prod_{d=3}^{w}(1-t^d)^{-\lfloor(d-1)/2\rfloor}\,,
\end{equation*}
since there are $\lfloor(d-1)/2\rfloor$ letters of weight $d$. For $w=10$ there are $39$ words, of which $20$ have length one, $17$ length two and $2$ length three.

\section{Evaluation of the determinants}\label{sec:paths}
For $(i,j)=(2,4)$ or $(3,3)$ we compute the last column of~\eqref{eq:det} by encoding the two sides of a plane partition as nonintersecting paths. We keep $a+b+c=0$ until we evaluate at $p$.

Use commuting variables $\xi,\eta$ with $\xi^2=\eta^2=0$ and set $f(x)=\xi x^i+\eta x^j$. A box of weight $x$ contributes $\mathrm{e}^{f(x)}=(1+\xi x^i)(1+\eta x^j)$. The markers distinguish the two insertions even if $i=j$. Define the series $Z_f$ and its four components by
\begin{equation}\label{eq:poly}
 Z_f=\sum_{\pi} q^{|\pi|}\exp\left(\sum_{(u,v,l)\in\pi} f(au+bv+cl)\right)
  =Z_0+\xi Z_1+\eta Z_2+\xi\eta Z_{12}
 \quad\bmod q^{N+1}\,.
\end{equation}
The required covariance is
\begin{equation}\label{eq:divide}
 U_{ij}\equiv[\xi\eta]\log Z_f=Z_{12}/Z_0-(Z_1/Z_0)(Z_2/Z_0)\pmod{q^{N+1}}\,.
\end{equation}
Here $Z_0$ is the unmarked sum, and $Z_1,Z_2,Z_{12}$ are the unnormalized sums for $P_i,P_j,P_iP_j$ in~\eqref{eq:U}. In particular both insertions may occur at the same box. For integral weights all four sums have integer coefficients, and $Z_0(0)=1$ permits recursive division over the integers.

\subsection{A path formula}
In this section $\lambda$ denotes the central slice and $\lambda_r$ its $r$th part. Put $h=\lfloor\sqrt N\rfloor$. If $\lambda_r>0$, the order ideal contains $(r-1,r-1,0)$ and therefore at least $r^2$ boxes. Thus $\ell(\lambda)\le h$ for volume at most $N$, and we pad $\lambda$ with zeros to length $h$.

For each central box $(r,s)$ define its positive-side length to be the largest $d\ge0$ such that $(r-1+d,r-1,s-1)\in\pi$. Define the negative-side length by exchanging the first two coordinates. Write $\ell^{+}_{r,s}$ and $\ell^{-}_{r,s}$ for the two lengths.

Plane partitions with central slice $\lambda$ correspond bijectively to pairs of arrays of nonnegative integers on $\lambda$, each weakly decreasing along rows and strictly decreasing down columns. The volume of the associated plane partition is
\begin{equation*}
 |\lambda|+\sum_{(r,s)\in\lambda}(\ell^+_{r,s}+\ell^-_{r,s})\,.
\end{equation*}
Decreasing the third coordinate gives the row inequality. For $r>1$, decreasing the second coordinate of the last box on the positive side gives a box in row $r-1$ at distance $\ell^+_{r,s}+1$ from the center. This holds also when $\ell^+_{r,s}=0$. Decreasing the first coordinate gives the analogous assertion on the negative side.

Conversely, include each central box and all boxes at distances from one through the prescribed length on each side. Decreasing the larger of the first two coordinates shortens the distance by one. Decreasing the smaller one uses the strict column inequality, and at a central box the two possible decreases use the two different column inequalities. The row inequality permits decreases of the third coordinate. We obtain an order ideal, and its disjoint decomposition into central boxes and the two sets of outer boxes gives the volume formula.

Use $\nu=a$ for the positive side and $\nu=b$ for the negative side. The two matrices $\mathbf{A}_a,\mathbf{A}_b$ have rows $1\le r\le h$ and columns $-h\le e<N$ in decreasing order of $e$. On the integer grid $[-h,N-1]\times[0,N-1]$, the $(r,e)$ entry of $\mathbf{A}_\nu$ is the sum of the products of step weights over all paths from $(-r,N-1)$ to $(e,0)$ using unit south and east steps. South steps have weight one. An east step ending at $(d,l)$ has weight
\begin{equation*}
 q^l\exp\left(\sum_{m=1}^l f(\nu m+cd)\right)\,.
\end{equation*}
For $-h\le e<N$ define the central factors $C_e$ and the common shift $J$ by
\begin{equation*}
 C_e=q^{e+h}\exp\left(\sum_{d=1-h}^{e} f(cd)\right),\qquad
 J=h(h-1)/2 \,.
\end{equation*}
Write $\diag(C_e)$ for the diagonal matrix in the same endpoint order, and use the superscript $t$ for transpose.

\begin{lemma}\label{lem:paths}
With $Z_f$ as in~\eqref{eq:poly}, one has
\begin{equation}\label{eq:pathdet}
 \det\big(\mathbf{A}_a\diag(C_e) \mathbf{A}_b^{\,t}\big)
 \equiv \left(\prod_{r=1}^h C_{-r}\right) Z_f
 \pmod{q^{N+J+1}} \,.
\end{equation}
\end{lemma}
\begin{proof}
Fix any choice of columns $e_1>\cdots>e_h$. Since $e_h\ge-h$ and the endpoints are distinct integers, $e_r\ge-r$ for all $r$. Thus $\lambda_r=e_r+r$ defines a partition. Conversely, every partition padded to length $h$ with $\lambda_1\le N$ defines such a choice.

In the corresponding minor of $\mathbf{A}_\nu$, intersecting path families cancel in pairs. Fix a topological order of the grid vertices in which every step goes forward. At the first shared vertex exchange the tails of the first two paths through it in source order. This involution preserves weight and reverses the endpoint permutation sign. Disjoint paths preserve horizontal order, since at each level their horizontal segments, possibly single vertices, are disjoint and their order persists on descent. Thus only the identity permutation remains.

Path $r$ has $\lambda_r$ east steps, at weakly decreasing levels $l_{r,s}$ for $1\le s\le\lambda_r$. These levels determine the path. Step $s$ ends at horizontal coordinate $s-r$. The vertical lines common to paths $r$ and $r+1$ have coordinates $s-r-1$ for $1\le s\le\lambda_{r+1}$. On such a line path $r$ descends to level $l_{r,s}$ before its step $s$, while path $r+1$ descends from level $l_{r+1,s}$ after its step $s$. On the first common line path $r$ starts at height $N-1$. If $l_{r,s-1}>l_{r+1,s-1}$, then it starts the next descent above $l_{r+1,s}$. Induction shows that disjointness requires $l_{r,s}>l_{r+1,s}$ throughout. Conversely, these inequalities separate the two segments on every common line. On each vertical line the paths that meet it have consecutive row indices, because both the source and endpoint coordinates decrease with the row index. Thus the inequalities separate all paths.

Each minor therefore enumerates the arrays on its side with entries at most $N-1$. An east step at level $l$ contributes precisely the $l$ outer boxes with weights $\nu m+c(s-r)$ for $1\le m\le l$, by~\eqref{eq:slicebox}. After cancelling the common power of $q$, the center contributes in row $r$ the factor
\begin{equation*}
 \frac{C_{e_r}}{C_{-r}}=
 q^{\lambda_r}\exp\left(\sum_{s=1}^{\lambda_r}f(c(s-r))\right)\,.
\end{equation*}
The Cauchy--Binet formula pairs the two minors with the same endpoints and inserts $\prod_r C_{e_r}$. All plane partitions of volume at most $N$ satisfy the grid bounds, since each side of length $l$ requires at least $l+1$ boxes and $\lambda_1\le N$. Moreover, $\prod_r C_{-r}$ has $q$-order $J=\sum_{r=1}^h(h-r)$ and its leading coefficient is an invertible exponential. Volumes greater than $N$ can only affect degrees at least $N+J+1$ of the determinant.
\end{proof}

\subsection{The last column at the chosen weights}
At $p=(1,1,-2)$ both path matrices coincide. We can compute the normalized determinant using only $q$-degrees zero through $N$. For $1\le r\le h$, $-h\le e<N$ and $0\le l<N$ let $A^{(l)}_{r,e}$ be the sum of the weights of paths from $(-r,N-1)$ to $(e,l)$. Use $A^{(N)}_{r,e}=\one_{e=-r}$ as a boundary condition and set all entries to the left of $-h$ equal to zero. The last step of a path gives
\begin{equation*}
 A^{(l)}_{r,e}=A^{(l+1)}_{r,e}
   +q^l\exp\Big(\sum_{m=1}^{l}f(m-2e)\Big)A^{(l)}_{r,e-1}
 \qquad(0\le l<N)\,.
\end{equation*}
At level $N-1$ the first term supplies the empty path at the source, and the second generates the horizontal steps there. Thus $\mathbf{A}=\mathbf{A}^{(0)}$ is determined by descending $l$ and ascending $e$. Throughout the calculation $\xi^2=\eta^2=0$.

Divide row $r$ of the matrix in~\eqref{eq:pathdet} by $C_{-r}$. Denote the resulting matrix by $\mathbf{R}$, with entries
\begin{equation*}
 R_{rs}=\sum_{e=-\min(r,s)}^{N-1} q^{e+r}
 \exp\Big(\sum_{d=1-r}^{e}f(-2d)\Big) A_{r,e}A_{s,e}\,.
\end{equation*}
A path from $(-r,N-1)$ cannot end to the left of $-r$. Applying this to both paths gives the lower limit and ensures $e+r\ge0$. In particular the displayed ratio of central factors is evaluated after cancellation, so no coefficient beyond degree $N$ is needed.

The constant matrix $\mathbf{J}_0=[q^0]\mathbf{R}$ has entries $(\mathbf{J}_0)_{rs}=\one_{r\le s}$. Indeed, a term of degree zero requires $e=-r$ and all east steps to be at level zero. This gives one path from each source precisely when $r\le s$, and both the step weights and the central ratio are then one. Thus $\det\mathbf{R}\equiv Z_f\pmod{q^{N+1}}$ by~\eqref{eq:pathdet} after cancellation of the common factor of order $J$. We can evaluate this determinant by ordinary elimination without row exchanges in
\[
  \Z[q,\xi,\eta]/(q^{N+1},\xi^2,\eta^2).
\]
At each step the constant matrix of the remaining block is still upper triangular with diagonal entries one. Each pivot has the form $1+v$ with $q\mid v$, so its inverse is $\sum_{k=0}^N(-v)^k$. The product of the pivots gives $Z_f$, and~\eqref{eq:divide} gives $U_{ij}(p)$. All operations commute with reduction modulo a prime.

To see the initial terms directly, observe that $P_iP_j$ vanishes on the one-box partition for both pairs. At size two the only nonzero contributions to $P_iP_j$ come from a box on one of the three axes, giving $[q^2]U_{ij}(p)=1^6+1^6+(-2)^6=66$. At size three the three straight shapes contribute $66(1+2^i)(1+2^j)$, and the three bent shapes contribute $4+2(1+(-2)^i)(1+(-2)^j)$. Normalization subtracts $66$, while the product of the means starts at degree four. The resulting coefficients are $5718$ and $5382$, respectively.

\begin{samepage}
\subsection{Determinants for both pairs}\label{sec:bothpairs}
Let $\mathbf{G}$ be the $N\times(N-1)$ matrix of word columns in~\eqref{eq:det}. Denote the matrix consisting of its first $N-1$ rows by $\mathbf{G}_0$ and its last row by $\mathbf{g}_N$.

\begin{lemma}\label{lem:moddet}
For $U=U_{24}(p),U_{33}(p)$, in this order, the last four columns of Table~\ref{tab:dets} give residues modulo the indicated prime. Here $\ell$ is prime, $\mathbf{G}_0$ is invertible over $\Z/\ell\Z$ in each row, and $\boldsymbol{\lambda}=(-\mathbf{g}_N\mathbf{G}_0^{-1},1)$ over that field.
\begin{center}
\tabtitle{tab:dets}{Determinants for the two index pairs modulo $\ell$}
\normalfont
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$w$ & $\ell$ & $N$ & $h$ & $\det \mathbf{G}_0$ & $[q^N]U$ & $\boldsymbol{\lambda}[U]_N$ & $\mathcal A_w(U)$\\
\midrule
10 & 101 & 40 & 6 & 73 & $(18,26)$ & $(67,50)$ & $(43,14)$\\
12 & 1009 & 85 & 9 & 250 & $(262,177)$ & $(13,524)$ & $(223,839)$\\
13 & 1009 & 122 & 11 & 71 & $(524,935)$ & $(514,771)$ & $(170,255)$\\
14 & 1009 & 175 & 13 & 535 & $(183,361)$ & $(642,963)$ & $(410,615)$\\
15 & 1009 & 250 & 15 & 87 & $(868,161)$ & $(857,781)$ & $(902,344)$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\end{samepage}
\begin{proof}
Form the columns of $\mathbf{G}$ by~\eqref{eq:letter} and convolution. For each pair form the last column by the elimination on $\mathbf{R}$ and the division in~\eqref{eq:divide}. All entries are integers before reduction. In particular we may evaluate the binomial coefficients in~\eqref{eq:letter} by Pascal's recurrence and reduce at each addition.

For clarity, the elimination giving the table is as follows. Write $m_{uk}$ for the current entries of $(\mathbf{G}\mid[U]_N)$. At step $d=1,\ldots,N-1$, choose the least $u$ with $d\le u<N$ and $m_{ud}\ne0$, and swap rows $d,u$ if necessary. Thus the last row is never used as a pivot row. Recording the sign of each swap, update all entries with $d<u\le N$ and $d<k\le N$ by
\begin{equation*}
 m_{uk}\ \longleftarrow\ m_{uk}-m_{ud}m_{dk}/m_{dd}\,.
\end{equation*}
Set the entries below each pivot in its column to zero after this update. The signed product of the first $N-1$ pivots gives the fifth column of the table. The last row now represents a linear combination of the original rows with last coefficient one that vanishes on $\mathbf{G}$. The nonzero pivot product makes this combination unique, so it is $\boldsymbol{\lambda}$. Equivalently, subtracting $\mathbf{g}_N\mathbf{G}_0^{-1}$ times the first $N-1$ rows from the last gives
\begin{equation*}
 \mathcal A_w(U)=(\det \mathbf{G}_0)\boldsymbol{\lambda}[U]_N\,.
\end{equation*}
This gives the last column from the fifth and seventh.
For instance, at weight twelve the generating product in Section~\ref{sec:tests} gives $84$ nonempty words. The two entries after elimination in the last row are $13$ and $524$ modulo $1009$. Multiplying by $250$, the signed product of the first $84$ pivots, gives $223$ and $839$ modulo $1009$.
\end{proof}

Each nonzero residue in the last column of Lemma~\ref{lem:moddet} proves that the corresponding integer determinant is nonzero over $\Q$. This argument imposes no condition on denominators in a hypothetical rational expansion. Since $\det \mathbf{G}_0\ne0$ modulo $101$, the first $39$ rows are independent over $\Q$. It follows that the truncation of $\cV_{10}^+$ to any initial segment of at most $39$ positive degrees is surjective, so degree $40$ is the first at which the test could detect failure.

\section{Geometric criteria for the weight bound}\label{sec:geom}

The constant and linear terms in $\Delta$ of the reduced vertex satisfy the required weight bound. The extra factor $\Delta_Y$ in~\eqref{eq:integral} makes every remaining term divisible by $\Delta_Y^3$. At total indices six, seven and eight we recover the integrals of this cube against a constant, a divisor and a product of two divisors, respectively. We then show that the last set of integrals determines whether the three pair sums have nonzero product anywhere on the fixed locus.

\subsection{The first two characteristic numbers}

In tangent weights, write $P_\kk$ in the free generators $\sigma_1,\sigma_2,\Delta$, as in~\eqref{eq:twojets} after negating the three weights. For $i+j=6$ let $b_{ij}$ be the coefficient of $\Delta^2$ in $i!j!P_{(i,j)}$. In the next lemma congruences of rational series are modulo $\cV_{10}^+$ and those of equivariant series are modulo $F_T\otimes_\Q\cV_{10}^+$.

\begin{lemma}\label{lem:divshift}
For $(i,j)=(2,4),(3,3)$ one has
\begin{equation}\label{eq:scalarob}
 b_{ij}\equiv-\tfrac14 U_{ij}(p),\qquad
 T^Y_{ij}(L,M)\equiv b_{ij} I_3(Y)\,.
\end{equation}
For every equivariant line bundle $A$ and integer $h$, writing $A^h=A^{\otimes h}$, one has
\begin{equation}\label{eq:lineob}
 T^Y_{34}(A^h,A^h)-T^Y_{34}(\OO_Y,\OO_Y)
 \equiv h(3b_{24}+4b_{33})J_Y(A)\,.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:hooks} and Proposition~\ref{prop:normal}, coefficients of $\Delta^0$ and $\Delta^1$ in a two-point reduced vertex of total index six belong to $\cV_{10}^+$. The remaining term is a scalar times $\Delta^2$ by homogeneity. At $p=(1,1,-2)$ the factor $\delta$ is $-1$ and $\Delta^2=4$. Since the total degree is even, the switch from function to tangent weights has no effect. This proves the first congruence by~\eqref{eq:affcov}. In~\eqref{eq:integral} every positive shift has total index at most five, so all its scalar coefficients lie in $\cV_9^+$ by the proof of Theorem~\ref{thm:range}. The external factor $\Delta_Y$ now gives the second congruence.

For~\eqref{eq:lineob} the subtraction removes the unshifted term of total index seven. The two shifts by one contribute $h c_1^T(A)$ times the scaled vertices of indices $(2,4)$ and $(3,3)$, with respective factors $3$ and $4$ from the factorials. Larger shifts again have total index at most five. The preceding argument gives~\eqref{eq:lineob}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lowcriteria}]
Use $\Lambda=\mathcal A_{15}$ from~\eqref{eq:det}. Its values on both $b_{ij}$ are nonzero by Lemma~\ref{lem:moddet} and~\eqref{eq:scalarob}. Moreover
\begin{equation*}
 -4\Lambda(3b_{24}+4b_{33})\equiv
 3\cdot902+4\cdot344\equiv46\pmod{1009}\,.
\end{equation*}
Here the left side is an integer by the first congruence of~\eqref{eq:scalarob} after applying $\Lambda$. Thus a nonzero $I_3(Y)$ gives both failures at six, and a nonzero $J_Y(A)$ gives an affine polynomial in $h$ with nonzero slope after applying $\Lambda$ to $T^Y_{34}(A^h,A^h)$. This proves necessity using only common lines.

For sufficiency take an arbitrary list and apply~\eqref{eq:integral}. The powers zero and one of $\Delta$ in every shifted vertex contribute to $\mathfrak k_1(Y)\cV_w^{[1]}+\mathfrak k_2(Y)\cV_w^{[2]}$, by~\eqref{eq:twojets} and the inclusion $\mathfrak k_2(Y)\subseteq\mathfrak k_1(Y)$. Up to total index six the only possible remainder is a scalar series times $I_3(Y)$. At total index seven the unshifted remainder is a multiple of $\int_Y\Delta_Y^3c_1=J_Y(\det TY)$, since a symmetric linear form is proportional to $\sigma_1$. A shift by one gives a multiple of $J_Y(E_i)$ for the shifted label $i$. Larger shifts have no remainder.

If $J_Y$ vanishes on all lines, then $I_3(Y)=0$ as well. Indeed, a trivial line with nonzero character $\chi$ gives $J_Y(A)=\chi I_3(Y)$ when $T$ is nontrivial. For the trivial torus the assertion follows by dimension. This proves both sufficiency statements.
\end{proof}

\subsection{Zero sum of the tangent weights}
At $v\in Y^T$, a tangent direction along the fixed locus has weight zero. The sum of all three weights is the restriction of $c_1^T(TY)$ to $v$. Thus the next corollary applies in particular when $c_1^T(TY)=0$.

\begin{corollary}\label{th:criterion}
Suppose the sum of the three tangent characters is zero at every point of $Y^T$. The filtered bound holds for all lists and equivariant lines on $Y$ if and only if $Y^T$ has no isolated point. More precisely, in the absence of isolated points,
\begin{equation*}
 C_{Y,\kk}(\EE)\in\mathfrak k_1(Y)\cV_w^{[1]}
\end{equation*}
for all such data. If $Y^T$ contains an isolated point, both nonmembership assertions of Theorem~\ref{th:negative} hold on $Y$ for all $L,M$.
\end{corollary}

\begin{proof}
We first check that $\Delta_Y^2|_F=0$ on every positive-dimensional fixed component $F$. On a fixed curve the two moving weights are opposite. The normal bundle splits into their weight subbundles, with equivariant roots $\chi+x,-\chi+y$ for a nonzero character $\chi$ and $x,y\in H^2(F,\Q)$. The sum $x+y$ is a factor of $\Delta_Y|_F$ by the factorization of $\Delta$. Its square vanishes on a curve. A fixed divisor would have just one nonzero tangent weight, contrary to the hypothesis. On a three-dimensional fixed component all weights vanish, so $\Delta_Y^2|_F$ is an ordinary class of complex degree six and is zero by dimension.

If there are no isolated fixed points, localization in~\eqref{eq:integral} allows us to replace each shifted vertex by its constant term in $\Delta$. By Lemma~\ref{lem:hooks} its coefficients belong to $\cV_w^{[1]}$, and the integrand still has a factor $\Delta_Y$. This proves the single-factor bound.

At an isolated fixed point $v$ put $e_v=e_T(T_vY)$. The zero sum implies $\Delta_Y|_v=-e_v$, so localization gives
\begin{equation}\label{eq:squares}
 I_3(Y)=-\sum_{v\ \mathrm{isolated}} e_v^2\,.
\end{equation}
If an isolated point exists, choose a cocharacter on which all the isolated tangent weights are nonzero. The sum of squares evaluates to a positive integer. Theorem~\ref{th:lowcriteria}(1) gives both failures.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:negative}]
For affine space restrict the full action to the volume-preserving subtorus. For $\Tot_S(K_S)$ set the independent fiber parameter to zero and retain the two-dimensional torus of $S$ with its canonical lift. The base function weights $a_v,b_v$ at each toric fixed point form a lattice basis by smoothness, and the third function weight is $-a_v-b_v$. This character is nonzero. A fixed point in the total space must lie over a fixed point of $S$, and the zero vector is the only fixed point in each such fiber. Thus in both examples the restriction preserves the isolated fixed locus and makes the tangent characters sum to zero.
In particular, every Euler denominator in the fixed-point formula for $I_3(Y)$ remains nonzero on restriction. Its specialization is nonzero by~\eqref{eq:squares}, so $I_3(Y)\ne0$ for the full action. Theorem~\ref{th:lowcriteria}(1) applies.
\end{proof}

\subsection{Two divisors from a common line bundle}

The two insertions of index four can both contribute to the second-order term of a twist. With $p=(1,1,-2)$ as above, define
\begin{equation}\label{eq:universalW}
 W_*=3U_{24}(p)+4U_{33}(p).
\end{equation}
For brevity in this section write $V_w=F_T\otimes_\Q\cV_w^+$, $AB=A\otimes B$, and $R_{ij}=i!j!P_{(i,j)}$ in tangent weights. For a divisor class $\alpha$ put
\begin{equation*}
 \ell_Y(\alpha)=8\int_Y\Delta_Y\,\alpha R_{34}(TY).
\end{equation*}

\begin{lemma}\label{lem:secondshift}
For $\alpha=c_1^T(A)$ and $h\in\Z$ one has
\begin{equation}\label{eq:quadraticshift}
 f_Y(A^h)\equiv f_Y(\OO_Y)+h\ell_Y(\alpha)-h^2 W_*\,\mathcal B_Y(A,A)
 \pmod{V_{10}}.
\end{equation}
In particular, for any two equivariant lines $A,B$,
\begin{equation}\label{eq:divisordifference}
 f_Y(AB)-f_Y(A)-f_Y(B)+f_Y(\OO_Y)
 \equiv -2 W_*\,\mathcal B_Y(A,B)\pmod{V_{10}}.
\end{equation}
\end{lemma}
\begin{proof}
By~\eqref{eq:integral}, the factorials in the covariance give
\begin{equation*}
 f_Y(A^h)=\sum_{i,j=0}^4\binom4i\binom4j h^{i+j}
       \int_Y\Delta_Y\,\alpha^{i+j}R_{4-i,4-j}(TY).
\end{equation*}
Symmetry gives the stated linear term. For $i+j\ge3$ the remaining total index is at most five. The scalar coefficients of these vertices belong to $\cV_9^+$ by the proof of Theorem~\ref{thm:range}.

At order two, the shifts $(2,0),(0,2),(1,1)$ give $6R_{24}+6R_{42}+16R_{33}$. For each vertex the constant and linear terms in $\Delta$ have coefficients in $\cV_{10}^+$ by Lemma~\ref{lem:hooks} and Proposition~\ref{prop:normal}. This holds before integration, so multiplication by $\alpha^2$ preserves the weight estimate. The remaining term in the integral is
\begin{equation*}
 (12b_{24}+16b_{33})\,\mathcal B_Y(A,A)
 \equiv -W_*\,\mathcal B_Y(A,A)\pmod{V_{10}}
\end{equation*}
by~\eqref{eq:scalarob}. This proves~\eqref{eq:quadraticshift}. Taking the difference for $AB,A,B,\OO_Y$ cancels the constant and linear terms and gives~\eqref{eq:divisordifference}.
\end{proof}

The three determinants needed below are nonzero. In fact, by Lemma~\ref{lem:moddet},
\begin{equation}\label{eq:Wtests}
 \begin{aligned}
 \mathcal A_{10}(W_*)&\equiv3\cdot43+4\cdot14\equiv84&&\pmod{101},\\
 \mathcal A_{12}(W_*)&\equiv3\cdot223+4\cdot839\equiv998&&\pmod{1009},\\
 \mathcal A_{15}(W_*)&\equiv3\cdot902+4\cdot344\equiv46&&\pmod{1009}.
 \end{aligned}
\end{equation}
The coefficients of $q$ through $q^{40}$ in the difference thus give the exact identity
\begin{equation}\label{eq:fortydifference}
 \mathcal B_Y(A,B)=-
 \frac{\mathcal A_{10}\big(f_Y(AB)-f_Y(A)-f_Y(B)+f_Y(\OO_Y)\big)}
      {2\mathcal A_{10}(W_*)}.
\end{equation}

\subsection{Differences of fixed point classes}\label{sec:pointclasses}

To pass from the vanishing of $\mathcal B_Y$ to a local condition, we compare two fixed points on a smooth connected projective threefold. Their ordinary cohomology classes agree. In equivariant cohomology their difference is a sum of characters times classes of codimension two. We will express the latter classes as sums of products of divisors.

Let $X$ be a smooth connected complex projective threefold with a $T$-action. Fix a $T$-linearized ample line bundle $H$ and write $\eta=c_1^T(H)$. Let $\rho$ be the Picard number of $X$. Choose $T$-linearized line bundles $L_1,\ldots,L_\rho$ whose ordinary first Chern classes form a basis of the rational N\'eron--Severi space $\operatorname{NS}(X)_\Q$, and put $\alpha_i=c_1^T(L_i)$. These choices are possible since a positive power of each line bundle admits a linearization by~\cite[Lemma~2.9]{Br}. For $v\in X^T$ denote the equivariant Gysin class of the point by $[v]_T$. In this subsection the superscript in $H^j$ is the ordinary cohomological degree, so divisors lie in $H^2$.

\begin{lemma}\label{lem:pointdifference}
For any $v,w\in X^T$, the class $[v]_T-[w]_T$ in $H_T^6(X,\Q)$ is a rational linear combination of classes of the forms
\begin{equation}\label{eq:pointspan}
 \chi\eta\alpha_i,\qquad \chi\chi'\alpha_i,\qquad \chi\chi'\chi'',
\end{equation}
where $1\le i\le\rho$ and $\chi,\chi',\chi''$ range over characters of $T$.
\end{lemma}

\begin{proof}
Write $T=(\C^\times)^d$ and let $T_s$ be the product of the first $s$ factors. Fix $N\ge4$, put $U=\C^{N+1}\setminus\{0\}$ and form the associated bundles
\begin{equation*}
 Z_s=U^s\times_{T_s}X\longrightarrow(\PP^N)^s,\qquad
 0\le s\le d,\qquad Z_0=X.
\end{equation*}
Each $Z_s$ is smooth and projective. Indeed, an equivariant embedding of $X$ into the projective space of a representation exists by~\cite[Corollary~2.14]{Br}. It realizes $Z_s$ as a closed subvariety of a projective bundle over $(\PP^N)^s$.

These spaces compute rational $T_s$-equivariant cohomology through degree six. To see this, the Borel construction of $U^s\times X$ for the diagonal action maps to $Z_s$ with contractible fiber and to the Borel construction of $X$ with fiber $U^s$. The latter fiber is $2N$-connected, so both pullbacks are isomorphisms through degree $2N$. They identify the line bundle classes and the Gysin classes of the sections defined by fixed points. We use $\eta,\alpha_i$ on every $Z_s$ by restricting the original linearizations. Write $\xi_j$ for the hyperplane class of the $j$th base factor pulled back to $Z_s$, a coordinate character up to sign.

For $s\ge1$, choose a point of the last base factor and a nonzero vector representing it. This identifies the slice over that point with $Z_{s-1}$, with inclusion $\iota_s:Z_{s-1}\hookrightarrow Z_s$. In degrees $2k$ for $1\le k\le3$ we have
\begin{equation}\label{eq:slicekernel}
 \ker\big(\iota_s^*:H^{2k}(Z_s,\Q)\longrightarrow H^{2k}(Z_{s-1},\Q)\big)
 =\xi_s H^{2k-2}(Z_s,\Q).
\end{equation}
Indeed, pull back $\OO(-1)$ from the last factor and remove its zero section. The resulting space is $Z_{s-1}\times U$, since a nonzero vector trivializes the last principal $\C^\times$-bundle. Restriction to the chosen vector induces an isomorphism in these degrees by the K\"unneth formula. Thus $\iota_s^*$ has the same kernel as pullback to the punctured line bundle. Its Gysin sequence gives~\eqref{eq:slicekernel}.

For a rational class of type $(k,k)$ in this kernel we may choose a rational preimage of type $(k-1,k-1)$ under multiplication by $\xi_s$. Indeed, the map
\begin{equation*}
 \xi_s\cup-:H^{2k-2}(Z_s,\Q)(-1)\longrightarrow H^{2k}(Z_s,\Q)
\end{equation*}
is a morphism of pure Hodge structures, since the Tate twist $(-1)$ raises both Hodge indices by one. The source admits a polarization. The orthogonal complement of the kernel is a rational Hodge substructure and maps isomorphically onto the image~\cite[\S2, p.~20, Lemma~2.10 and Theorem~2.11]{Voi}.

We now induct on $s$. At $s=0$, rational classes of type $(1,1)$ are spanned by the ordinary classes of the $\alpha_i$. Multiplication by the ordinary class of $\eta$ identifies $H^2(X,\Q)$ with $H^4(X,\Q)$ and sends type $(1,1)$ onto type $(2,2)$. Thus the products $\eta\alpha_i$ span the rational classes of type $(2,2)$. These assertions use the Lefschetz theorem on $(1,1)$-classes and hard Lefschetz in dimension three~\cite[\S2, pp.~21--23, Corollary~2.13 and Theorem~2.19]{Voi}. Finally, $[v]=[w]$ in $H^6(X,\Q)$ by connectedness.

Suppose the assertions hold on $Z_{s-1}$. Restrict a rational $(1,1)$-class on $Z_s$ to $Z_{s-1}$ and express the restriction in $\alpha_i$ and $\xi_j$ for $j<s$. Subtract the same expression on $Z_s$. By~\eqref{eq:slicekernel} the remainder is a rational multiple of $\xi_s$. For a rational $(2,2)$-class the same procedure leaves $\xi_s$ times a rational $(1,1)$-class on $Z_s$. Consequently the rational $(2,2)$-classes on $Z_s$ are spanned by
\begin{equation*}
 \eta\alpha_i,\qquad \xi_j\alpha_i,\qquad \xi_j\xi_l
 \qquad(1\le i\le\rho,\ 1\le j,l\le s).
\end{equation*}

The two point sections are transverse to the slice, so their difference of classes restricts to the corresponding difference on $Z_{s-1}$. Subtract the expression given there by induction, lifting each coordinate character by the same $\xi_j$ on $Z_s$. The remainder has type $(3,3)$ since the sections are algebraic. By~\eqref{eq:slicekernel} and the Hodge lifting argument it is $\xi_s$ times a rational $(2,2)$-class. The preceding span gives precisely the three forms in~\eqref{eq:pointspan}. Taking $s=d$ proves the lemma.
\end{proof}

\subsection{From divisor integrals to tangent weights}

The preceding lemma compares values at different fixed points. On an open threefold we can compare with a point of the boundary. On a projective threefold we use opposite signs at the two extremes of a one-parameter subgroup.

\begin{proposition}\label{prop:bilinearlocal}
If $\mathcal B_Y(A,B)=0$ for all equivariant lines $A,B$, then $\Delta_Y|_v=0$ at every $v\in Y^T$.
\end{proposition}
\begin{proof}
We may work on one connected component at a time. The torus is connected and preserves each component. Both test lines on one component extend by lines with zero character and trivial underlying bundle elsewhere. Components with empty fixed locus require no argument, and for the trivial torus all weights vanish.

Assume $Y$ is connected and choose a smooth projective equivariant compactification $X$. For this, immerse $Y$ equivariantly in the projective space of a representation by~\cite[Corollary~2.14]{Br} and take its closure. Apply equivariant embedded resolution~\cite[Theorem~1.0.2(b)--(d)]{Wlo} to this closure in the ambient projective space. The strict transform after the ambient blowups is smooth and projective, and the morphism is an isomorphism over the smooth locus of the closure, which contains $Y$. If $Y$ is projective, take $X=Y$.

For $v,w\in X^T$ restrict~\eqref{eq:pointspan} to $Y$. In each term a character pulls out of the integral, and each of the two remaining factors is the first Chern class of an equivariant line bundle. This includes character classes, obtained from trivial bundles. Our hypothesis gives
\begin{equation}\label{eq:pointpairing}
 \int_Y\Delta_Y^3\,\big([v]_T-[w]_T\big)|_Y=0.
\end{equation}
A point in the boundary contributes zero. For $v\in Y^T$ the contribution is $(\Delta_Y|_v)^3$, even when the fixed component $F$ through $v$ has positive dimension. Indeed, for $i:F\hookrightarrow Y$ and $j:\{v\}\hookrightarrow F$ the self-intersection formula gives $i^*[v]_T=e_T(N_{F/Y})j_*1$. The Euler class cancels the localization denominator, and all other components contribute zero.

Choose an equivariant embedding $X\subset\PP(V)$, where $\PP(V)$ parametrizes lines in a representation $V$. Choose an integral cocharacter separating the distinct $T$-weights of $V$. The limit of any point as the parameter tends to zero lies in the projectivization of a single weight space and is therefore $T$-fixed. If $X\setminus Y$ is nonempty, taking a limit there gives a boundary fixed point $w$. Equation~\eqref{eq:pointpairing} now gives $(\Delta_Y|_v)^3=0$ for each $v\in Y^T$.

It remains to treat $Y=X$. By~\eqref{eq:pointpairing} the cubes $(\Delta_Y|_v)^3$ are equal as character polynomials. Suppose that $\Delta_Y|_v\ne0$ at some $v$. Choose the separating cocharacter also to avoid the three hyperplanes defined by the pair sums at $v$. This is possible since only finitely many proper hyperplanes are excluded. Replace $V$ by the linear span of $X$ if necessary. The smallest and largest weights for the cocharacter both occur as nonzero coordinates of points of $X$. Taking limits at zero and infinity shows that both extreme weight spaces contain lines representing points of $X^T$.

At the minimum the tangent weights evaluated on the cocharacter are all nonnegative. Indeed, in the ambient projective space they are differences of weights with the minimum subtracted. At the maximum they are all nonpositive. The cube of the product of the three pair sums is therefore nonnegative at the minimum and nonpositive at the maximum. Its common value must be zero. This contradicts the choice of cocharacter at $v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:allcriteria}]
The first condition implies the second. The second gives the third by~\eqref{eq:necessary} with $i=j=4$, and the third gives the fourth by truncation. Assume the fourth condition. Apply $\mathcal A_{12}$ to~\eqref{eq:divisordifference}. Each of the four terms on the left has zero determinant by hypothesis. The error belongs to $V_{10}\subseteq V_{12}$, so~\eqref{eq:Wtests} implies $\mathcal B_Y(A,B)=0$.

By Proposition~\ref{prop:bilinearlocal} the fifth condition implies the sixth, since the character polynomial ring is an integral domain and $\Delta_Y|_v$ is the product of the three pair sums. Conversely, assume (6). On a fixed component $F$ the part of $\Delta_Y|_F$ of ordinary degree zero is the product of the three pair sums. It vanishes by hypothesis. If $\dim F\le2$, cubing therefore gives zero. On a three-dimensional fixed component $\Delta_Y$ is an ordinary class of complex degree three, so its cube again vanishes. Localization in~\eqref{eq:integral} eliminates every term with $\Delta^2$ or higher in the reduced vertex. The two remaining powers contribute as in the proof of Theorem~\ref{th:lowcriteria}. This proves (1) with the stated two-factor bound.

If the conditions fail, polarization yields a line $A$ with $\mathcal B_Y(A,A)\ne0$. Indeed, $2\mathcal B_Y(A,B)$ is the difference between $\mathcal B_Y(AB,AB)$ and the sum of the two diagonal values. Applying $\mathcal A_{15}$ to~\eqref{eq:quadraticshift} gives a polynomial in $h$ with leading coefficient $-\mathcal A_{15}(W_*)\mathcal B_Y(A,A)\ne0$ by~\eqref{eq:Wtests}. It has at most two roots in $F_T$. The determinant uses only the coefficients of $q$ through $q^{250}$, proving the last assertion.
\end{proof}

The first truncation that can detect failure for a single series at weight twelve has length $85$. Indeed, at weight twelve Lemma~\ref{lem:moddet} gives $\det \mathbf{G}_0\equiv250\pmod{1009}$. Hence the first $84$ rows already give an invertible square matrix over $\Q$, so $[V_{12}]_{84}=F_T^{84}$. The implication from (4) to (1) uses all common lines. Section~\ref{sec:projective} shows why a single line need not suffice. Formula~\eqref{eq:fortydifference} uses cancellation among different lines before testing at weight ten.

\subsection{A finite choice of line bundles}

Let $T$ be nontrivial. On each connected component meeting $Y^T$, take $X,H,L_i$ as in the proof above and restrict the lines to that component. Extend them trivially with zero character elsewhere. Let $P$ be the trivial line with a fixed nonzero character $\tau$ on the chosen component and zero character elsewhere.

\begin{corollary}\label{cor:finitelines}
The conditions of Theorem~\ref{th:allcriteria} hold if and only if the $2\rho+1$ values below vanish for every such component, with $\rho$ the Picard number of its chosen compactification.
\begin{equation}\label{eq:finitelines}
 \mathcal B_Y(H,L_i),\qquad \mathcal B_Y(P,L_i)\quad(1\le i\le\rho),
 \qquad \mathcal B_Y(P,P).
\end{equation}
Each value is determined by the coefficients of $q$ through $q^{40}$ in the difference in~\eqref{eq:fortydifference}.
\end{corollary}
\begin{proof}
Necessity follows from condition~(5). On the chosen component the second and third groups in~\eqref{eq:finitelines} are $\tau$ times the corresponding integrals against $\alpha_i$ and $\tau^2$ times the integral against $1$, respectively. Since $\tau$ is invertible in $F_T$, their vanishing handles the last two forms in~\eqref{eq:pointspan} for arbitrary characters. The first group handles the remaining form. Thus~\eqref{eq:pointpairing} holds on each component and the proof of Proposition~\ref{prop:bilinearlocal} applies.
\end{proof}

\section{The first failure and examples}\label{sec:examples}

For a fixed action, the first failure is the least total index for which some list and some choice of lines violate the filtered bound. Theorems~\ref{thm:range}, \ref{th:lowcriteria} and~\ref{th:allcriteria} give the classification in Table~\ref{tab:failure}. Vanishing of $J_Y$ or $\mathcal B_Y$ means vanishing for all equivariant lines in its arguments.
\begin{center}
\tabtitle{tab:failure}{First failure of the filtered bound by total index}
\begin{tabular}{@{}ll@{}}
\toprule
Conditions & First failure\\
\midrule
$I_3(Y)\ne0$ & Six\\
$I_3(Y)=0$, $J_Y\ne0$ & Seven\\
$J_Y=0$, $\mathcal B_Y\ne0$ & Eight\\
$\mathcal B_Y=0$ & None\\
\bottomrule
\end{tabular}
\end{center}
Indeed, inserting a trivial line with nonzero character in $\mathcal B_Y$ recovers $J_Y$ up to a nonzero scalar in $F_T$, and the same operation on $J_Y$ recovers $I_3(Y)$. For the trivial torus all three vanish by dimension. Affine space with its full torus realizes the first row. We begin with the third row, which shows that the cutoff in Theorem~\ref{th:allcriteria} cannot be lowered.

\subsection{First failure at eight on a projective threefold}\label{sec:projective}

Let $E$ be an elliptic curve and set $Y=E\times\PP^1\times\PP^1$. A two-dimensional torus acts trivially on $E$ and independently on the two projective lines, with tangent weights $\pm a$ and $\pm b$, respectively. There are four fixed curves $F_{\epsilon,\nu}$, with tangent weights $0,\epsilon a,\nu b$ for $\epsilon,\nu\in\{1,-1\}$. The tangent bundle of $E$ and the ordinary normal bundles of the fixed curves are trivial. Consequently
\begin{equation*}
 \frac{\Delta_Y^3|_{F_{\epsilon,\nu}}}{e_T(N_{F_{\epsilon,\nu}/Y})}
 =a^2 b^2(\epsilon a+\nu b)^3.
\end{equation*}
This expression has ordinary degree zero, so $I_3(Y)=0$. Every line bundle has the same degree on the four curves since they are homologous fibers. The sum of the four displayed polynomials is zero, so $J_Y=0$.

Let $L$ be the pullback of a degree-one line bundle on $E$ with trivial torus action. Let $U,V$ be the pullbacks of the tangent bundles of the first and second projective lines with their natural linearizations. Multiplying the four polynomials by $\epsilon a$ and summing gives the first of the following identities. Multiplication by $\nu b$ gives the second.
\begin{equation*}
 \mathcal B_Y(L,U)=4a^4b^2(a^2+3b^2),\qquad
 \mathcal B_Y(L,V)=4a^2b^4(b^2+3a^2).
\end{equation*}
Thus $\mathcal B_Y\ne0$, although $f_Y(\OO_Y)=0$ because the integrand in~\eqref{eq:integral} has only ordinary degree zero on each fixed curve.

Now let $A=L\otimes U$ and $A'=L\otimes V$. For every nonzero integer $m$ both $f_Y(A^m)$ and $f_Y((A')^m)$ fail the $85$-coefficient test at weight twelve and the $250$-coefficient test at weight fifteen. To see this, the difference $c_1^T(U)-c_1^T(V)$ and the tangent roots have only ordinary degree zero on the fixed curves. Hence the linear terms in~\eqref{eq:quadraticshift} agree, and $\mathcal B_Y(U,U)=\mathcal B_Y(V,V)=0$. Subtracting the two quadratic expansions yields
\begin{equation*}
 f_Y(A^m)-f_Y((A')^m)
 \equiv -8m^2a^2b^2(a^4-b^4)\,W_*
 \pmod{F_T\otimes_\Q\cV_{10}^+}.
\end{equation*}
By~\eqref{eq:Wtests} both determinants of this difference are nonzero. The involution interchanging $a$ and $b$ exchanges the two series and preserves each truncated space. If one series passed either test, the other would pass the same test, contradicting the corresponding nonzero determinant.

\subsection{First failure at eight on a toric threefold}

Take $Y=\Tot_{\PP^1\times\PP^1}\OO(-8,3)$. Let $\C^\times$ act on the first projective line with tangent weights $\pm u$ and trivially on the second. Use the lift from $(T\PP^1)^{\otimes(-4)}$ on the first factor and the trivial action on $\OO(3)$ on the second. This is a subtorus of the dense torus of $Y$. Over the two base fixed curves the fiber weights are nonzero, so the fixed locus consists of the two curves in the zero section.

Write $H$ for the hyperplane class of the second projective line and $y=\pm u$ for the tangent weight on the first. The three tangent roots along a fixed curve $F$ are $2H,y,-4y+3H$. Since $H^2=0$,
\begin{equation*}
 \frac{\Delta_Y^3|_F}{e_T(N_{F/Y})}
 =\frac{(y+2H)^3(-4y+5H)^3(-3y+3H)^3}{y(-4y+3H)}
 =-432y^7.
\end{equation*}
Indeed, after factoring out the constant term the coefficient of $H/y$ is $6-15/4-3+3/4=0$. The two curves are homologous and the constants have opposite signs. Thus $J_Y=0$. Take $A$ to be the pullback of $\OO(1)$ from the second factor with trivial action, and $B$ the pullback of the tangent bundle from the first with its natural action. We obtain
\begin{equation*}
 \mathcal B_Y(A,B)=-432\sum_{y=\pm u} y^8=-864u^8\ne0.
\end{equation*}
This example shows that total index seven is insufficient even for subtori of smooth toric threefolds.

\subsection{An explicit test with invariant divisors}\label{sec:torictest}

For a toric threefold one can select the test lines directly from the fan. The construction uses three divisors through a fixed point and hence total index nine. We first give the extraction formula for any number of divisors on a threefold satisfying the standing hypotheses.

We can isolate a single coefficient without varying the two line bundles independently. For $m\ge1$ let $A_1,\ldots,A_m$ be equivariant line bundles with $\alpha_l=c_1^T(A_l)$, and for $S\subseteq\{1,\ldots,m\}$ put $A_S=\bigotimes_{l\in S}A_l$, with $A_\varnothing=\OO_Y$. For $0\le i\le2$ define
\begin{equation*}
 Q_i=\sum_{S\subseteq\{1,\ldots,m\}}(-1)^{m-|S|}
 C_{Y,(i,6+m-i)}(A_S,A_S)\,.
\end{equation*}

\begin{lemma}\label{lem:extract}
For each $m\ge1$ the following congruence holds modulo $F_T\otimes_\Q\cV_{10}^+$.
\begin{equation}\label{eq:alternating}
 Q_2-mQ_1+\binom{m+1}{2}Q_0
 \equiv -\frac{U_{24}(p)}{4\cdot 2!\,4!}
 \int_Y\Delta_Y^3\alpha_1\cdots\alpha_m\,.
\end{equation}
If the integral is nonzero, at least one of the series in the three alternating sums fails the weight-fifteen test on the coefficients of $q$ through $q^{250}$. For $1\le m\le5$ this contradicts the filtered bound at total index $6+m$.
\end{lemma}
\begin{proof}
For an integer vector $\mathbf h=(h_1,\ldots,h_m)$ write $A(\mathbf h)=\bigotimes_l A_l^{h_l}$. Use the unscaled series and form the polynomial
\begin{equation*}
 G_{\mathbf h}(z)=\sum_{i=0}^{6+m}z^i C_{Y,(i,6+m-i)}\big(A(\mathbf h),A(\mathbf h)\big)\,.
\end{equation*}
In~\eqref{eq:integral} the two shifts by $a,b$ have the same class $\lambda=\sum_l h_l\alpha_l$. Their combined multiplier at $a+b=k$ is
$\sum_{a+b=k}z^a\lambda^k/(a!b!)=(1+z)^k\lambda^k/k!$.
Thus $G_{\mathbf h}$ is polynomial in $\mathbf h$, and
\begin{equation}\label{eq:mixedextract}
 [h_1\cdots h_m]G_{\mathbf h}(z)=(1+z)^m
 \sum_{i=0}^6z^i
 \int_Y\Delta_Y\alpha_1\cdots\alpha_m P_{(i,6-i)}(TY)\,.
\end{equation}
The $m!$ permutations of the distinct variables cancel the factorial in the exponential expansion.

Modulo $F_T\otimes_\Q\cV_{10}^+$ the degree in $\mathbf h$ is at most $m$. Each higher degree would involve a shift to total index at most five, whose scalar coefficients lie in $\cV_9^+$. The alternating sum over subsets, evaluated at the corresponding zero-one vectors, kills every monomial missing a variable. It therefore extracts $h_1\cdots h_m$ modulo this space. In particular the first three coefficients of the left side of~\eqref{eq:mixedextract} agree with $Q_0,Q_1,Q_2$ modulo the same space.

Multiply~\eqref{eq:mixedextract} by $(1+z)^{-m}$ and take $[z^2]$. This gives the combination on the left of~\eqref{eq:alternating}. On the right only $P_{(2,4)}$ occurs. By the coefficient calculation in the proof of Lemma~\ref{lem:divshift} it contributes $b_{24}/(2!\,4!)$ times the indicated integral. This proves the congruence. For a nonzero integral, Lemma~\ref{lem:moddet} gives a nonzero value of $\mathcal A_{15}$ on the combination. Thus at least one summand fails the test on $250$ coefficients. For $m\le5$ the predicted weight is $10+m\le15$.
\end{proof}

Now let $Y$ be a smooth quasi-projective toric threefold and $T$ a subtorus of its dense torus with $Y^T$ projective. At each fixed point $v$ of the dense torus let $D_1,D_2,D_3$ be the three invariant prime divisors through $v$. Let $\mathcal L_v$ be the set of all subset products of $\OO_Y(D_1),\OO_Y(D_2),\OO_Y(D_3)$, including the empty product. Use the linearizations with invariant defining sections, restricted to $T$.

\begin{corollary}\label{th:toric}
The following are equivalent.
\begin{enumerate}
\item The filtered bound holds for every list and every choice of equivariant lines.
\item For every equivariant line bundle $A$ and all $i,j\ge0$ with $i+j=9$, the bound holds for $C_{Y,(i,j)}(A,A)$.
\item For every fixed point $v$ of the dense torus, every $A\in\mathcal L_v$ and every $i\in\{0,1,2\}$,
\begin{equation*}
 [T^Y_{i,9-i}(A,A)]_{122}\in [F_T\otimes_\Q\cV_{13}^+]_{122}\,.
\end{equation*}
\item At each point of $Y^T$ two of the three tangent weights sum to zero.
\end{enumerate}
If the last condition fails, then for some equivariant line bundle $A$ and some $i,j\ge0$ with $i+j=9$ one has $T^Y_{ij}(A,A)\notin F_T\otimes_\Q\cV_{15}^+$.
\end{corollary}
\begin{proof}
Theorem~\ref{th:allcriteria} gives the implication from the fourth condition to the first, and the first implies the second. The second implies the third by~\eqref{eq:cov} and truncation, since $9+2+2=13$. Suppose the fourth condition fails on a fixed component $F$. The weight decomposition of $TY|_F$ has locally constant multiplicities, so the product of the pair sums is nonzero everywhere on $F$.

Let $G$ be the dense torus of $Y$. Since $G$ is connected and commutes with $T$, it preserves $F$. Among its finitely many orbits in $F$ choose one of minimal dimension. It is closed, since the boundary of an orbit consists of lower-dimensional orbits. It is projective as a closed subset of $F$, and an orbit of a torus is itself a torus. Thus the orbit is a point $v$.

The three rays of the smooth maximal cone corresponding to $v$ give invariant prime divisors $D_1,D_2,D_3$. In the affine chart of the cone these are the three coordinate planes. Their common intersection has no other orbit, since any cone containing all three rays contains the maximal cone. Thus they cut out $v$ transversely with multiplicity one. Give $A_l=\OO_Y(D_l)$ the linearization for which the defining section is invariant and restrict to $T$. Then $\alpha_1\alpha_2\alpha_3=[v]_T$, the equivariant class of the inclusion of the point, and
\begin{equation*}
 \int_Y\Delta_Y^3\alpha_1\alpha_2\alpha_3
 =(\Delta_Y|_v)^3\ne0\,.
\end{equation*}
This equality uses the projection formula for the proper inclusion of $v$ and also holds when $F$ has positive dimension. Apply $\mathcal A_{13}$ to~\eqref{eq:alternating} with $m=3$. It vanishes on $\cV_{10}^+$ and uses only the coefficients of $q$ through $q^{122}$. By Lemma~\ref{lem:moddet} its value on $U_{24}(p)$ is $170$ modulo $1009$. The right side therefore has nonzero determinant, whereas the third condition would give zero on the left. The factors $i!(9-i)!$ relating the two normalizations do not affect membership. This proves the equivalence. The weight-fifteen assertion follows from Lemma~\ref{lem:extract} at the same point.
\end{proof}

There is also a shorter test if one forms the alternating combination first. At each fixed point of the dense torus take $m=3$ and the three divisor lines through that point. Then
\begin{equation*}
 \mathcal A_{10}(Q_2-3Q_1+6Q_0)
 =-\frac{\mathcal A_{10}(U_{24}(p))}{4\cdot 2!\,4!}(\Delta_Y|_v)^3\,.
\end{equation*}
The scalar is nonzero by Lemma~\ref{lem:moddet}. Thus a single determinant on the coefficients of $q$ through $q^{40}$ in this combination at each point suffices. The weight-ten test here applies to the combination. The individual series in Corollary~\ref{th:toric} have predicted weight thirteen. The test in that corollary uses at most twenty-four individual series at each fixed point of the dense torus.

\subsection{Local curves}

Let $B$ be a smooth projective curve, let $N_1,N_2$ be line bundles on $B$, and put $Y=\Tot_B(N_1\oplus N_2)$. Suppose $T$ acts trivially on $B$ with nonzero characters $u,v$ on the respective summands. They need not be independent.
\begin{corollary}\label{cor:curve}
The bound holds for all lists and lines on $Y$ if and only if $u+v=0$. If $u+v\ne0$, the first failure occurs at six when $I_3(Y)\ne0$ and at seven when $I_3(Y)=0$.
\end{corollary}
\begin{proof}
The fixed locus is the zero section, with tangent weights $0,u,v$. For $u+v=0$ Corollary~\ref{th:criterion} gives the single-factor bound. Otherwise pull back a line of degree one on $B$ with trivial fiber character to obtain $A$. In the integral for $J_Y(A)$ its Chern class already accounts for the dimension of the curve. The remaining factor is evaluated in ordinary degree zero. Hence
\begin{equation*}
 J_Y(A)=\frac{(uv(u+v))^3}{uv}=u^2v^2(u+v)^3\ne0\,.
\end{equation*}
Theorems~\ref{thm:range} and~\ref{th:lowcriteria} now give the two alternatives.
\end{proof}

The number deciding between six and seven can be computed directly. Put $d_l=\deg N_l$, $\chi=\int_B c_1(TB)$, $\alpha=u+c_1(N_1)$ and $\beta=v+c_1(N_2)$. Modulo terms of ordinary degree at least two the localized integrand for $I_3(Y)$ is
\begin{equation*}
 \frac{(\alpha+c_1(TB))^3(\beta+c_1(TB))^3(\alpha+\beta)^3}{\alpha\beta}
 =\alpha^2\beta^2(\alpha+\beta)^3+3c_1(TB)\alpha\beta(\alpha+\beta)^4\,.
\end{equation*}
Taking ordinary degree one gives
\begin{equation*}
 I_3(Y)=uv(u+v)^2
 \big(v(5u+2v)d_1+u(2u+5v)d_2+3(u+v)^2\chi\big)\,.
\end{equation*}
For independent $u,v$ the coefficients of $v^2,u^2,uv$ in parentheses vanish simultaneously exactly when $d_1=d_2=\chi=0$.

For instance, when $B$ is elliptic and both $N_i$ are trivial as ordinary bundles, all tangent roots on the zero section have ordinary part zero. The integrand of $I_3(Y)$ after localization has no curve class, so $I_3(Y)=0$. For $u+v\ne0$ the first failure is therefore at seven, although the fixed locus has no isolated point.

\subsection{Local surfaces}

For any smooth projective surface $S$ and line bundle $M$, fiber scaling alone on $\Tot_S(M)$ gives two zero tangent weights along the zero section. Theorem~\ref{th:allcriteria} gives the two-factor bound for all lists and equivariant lines.

Now let $S$ be toric and $M$ linearized under its dense torus. Equip $Y=\Tot_S(M)$ with the lifted action and independent fiber scaling.
\begin{corollary}\label{cor:arbitraryM}
Put $A=K_Y^{-1}$ with its natural linearization. For all but at most one integer $h$,
\begin{equation*}
 T^Y_{34}(A^h,A^h)\notin F_T\otimes_\Q\cV_{15}^+\,.
\end{equation*}
In particular, at least one of the two common lines $\OO_Y$ and $K_Y^{-1}$ gives a failure. If some base fixed point has a fiber character of $M$ distinct from those at every other base fixed point, both failures of Theorem~\ref{th:negative} already occur at six for all lines.
\end{corollary}

\begin{proof}
At a base fixed point $v$ write $x_v,y_v$ for the two tangent weights, $\mu_v$ for the weight of $M$, and $z_v=u+\mu_v$ for the vertical tangent weight including the independent parameter $u$. Set $s_v=x_v+y_v$ and $p_v=x_vy_v$. The threefold fixed points are the origins of these fibers. Since $c_1^T(A)=c_1$, localization gives
\begin{equation*}
 J_Y(A)=\sum_v
 \frac{s_v^3(z_v^2+s_vz_v+p_v)^3(s_v+z_v)}{p_v z_v}\,.
\end{equation*}
For each distinct character $\mu$ the residue at $u=-\mu$ is $\sum_{\mu_v=\mu}s_v^4p_v^2$. The two base weights at each point are independent, so an integral cocharacter avoiding the finitely many zero hyperplanes of $x_v,y_v,s_v$ evaluates this sum to a positive number. Thus $J_Y(A)\ne0$, even if several fiber characters agree. For $I_3(Y)$ the factor $s_v+z_v$ is absent. A character occurring only once gives a nonzero residue $s_v^3p_v^2$. Both conclusions follow from Theorem~\ref{th:lowcriteria}.
\end{proof}

\appendix
\section{The second coefficient along a pair sum}\label{app:normal}

By~\eqref{eq:jetformula}, Proposition~\ref{prop:normal} reduces to a weight estimate for the polynomial $t^2 B(t)$. The dependence on $t$ recovers the full coefficient of $\Delta$ in~\eqref{eq:twojets}.

We first express the second variation as a sum over hooks and pairs of strips. When the two heights agree, an extra double pole cancels the variation of the hook markings. We then sum the other poles by cutting the strips in the opposite direction. Two equalities of indices produce boundary terms. Once these terms are combined, the symmetries of the residues give the odd Lambert series and the weight bound.

\subsection{Intervals of contents}

Return to the marked partition function $\mathcal Z$ used to define $B(t)$ just before~\eqref{eq:jetformula}. Take the function weights $(a,b,c)=(t+s/2,-t+s/2,1)$ and expand first in $s$ over $\Q(t)$. We take all limits and contour integrals at fixed $q$-degree and marker monomial. In a character, $\exp(v)$ denotes the monomial of additive weight $v$. Put $A_0=\exp(t)$ and $E=\exp(s)$. Thus $A=A_0 E^{1/2}$, $B=A_0^{-1}E^{1/2}$, $AB=E$ and $C=\exp(1)$, where $1$ denotes the normalized third weight.

Read the horizontal slices of a plane partition from the top down, starting with the empty diagram. A change at height $h\ge1$ is a strict increase of the diagram in passing from third coordinate $h$ to $h-1$. For integers $p<r$, let $[p,r)$ denote the set of integers $p,\ldots,r-1$. Adding one box at each content of such an interval gives a \emph{strip}. For a horizontal diagram let $d_i$ count its boxes of content $i$ and put
\[
 b_i=\max(0,-i),\qquad H_i=b_i+d_i,\qquad \epsilon_i=H_i-H_{i+1}.
\]
The boxes at $i$ are $(i+j,j)$ for $b_i\le j<H_i$. Closure under decreasing either coordinate is equivalent to $H_i\ge H_{i+1}\ge H_i-1$, so $\epsilon_i\in\{0,1\}$. A strip $[p,v)$ increases $H_i$ by one on the interval. It is allowed precisely when $(\epsilon_{p-1},\epsilon_{v-1})=(1,0)$, and it interchanges these entries.

\begin{lemma}\label{lem:twotypes}
Plane partitions whose inverse Euler weights have order two in $s$ arise either from two strips added at distinct heights or from one change to a diagram with two diagonal boxes. In the first case the factors of $w_\pi$ whose weights vanish at $s=0$ give $s^2$, and in the second they give $2s^2$.
\end{lemma}
\begin{proof}
Each nonempty change contributes at least one to the order formula~\eqref{eq:order}. Equality requires two nonzero successive differences, one equal to $1$ and the other to $-1$, so the change is a strip. For a single change from the empty diagram the counts increase to $d_0$ and decrease back to zero in steps of zero or one. Half the sum of the squared differences is then $d_0$.

To compute the vanishing factors, substitute $B=E/A$ and retain the powers of $E$ in $[A^0C^0]V$. These are precisely the terms of additive weight zero at $s=0$ for generic $t$. Let $Q_j$ denote the horizontal character of the slice at third coordinate $j$. With $\beta=(1-A^{-1})(1-B^{-1})$ and $Q=\sum_{j\ge0}C^j Q_j$, the vertex formula of Section~\ref{sec:low} gives
\[
 [C^0]V=\sum_{j\ge0}(Q_j-Q_{j+1})(1-\beta Q_j^*).
\]
For the counts of level $j$ we have
\[
 [A^{-i}]Q_j^*=\frac{E^{-b_i}-E^{-H_i}}{1-E^{-1}},\qquad
 [A^{-i}](1-\beta Q_j^*)=E^{-H_i}(\epsilon_{i-1}-\epsilon_i).
\]
For the second identity multiply $Q_j^*$ by $(1-A^{-1})(1-A/E)$ and use $H_i-H_{i+1}\in\{0,1\}$. Recall that $e_{i,j}$ counts the new boxes of content $i$ in passing from level $j+1$ to level $j$. In level $j$ they have second coordinates $H_i-e_{i,j},\ldots,H_i-1$. Multiplying their weights by the preceding coefficient gives their contribution to $[A^0C^0]V$, namely
\[
 (\epsilon_{i-1}-\epsilon_i)\sum_{\ell=1}^{e_{i,j}}E^{-\ell}.
\]
For a strip the differences telescope to $-1$ over the interval, using the entries after the exchange. For one change of diagonal length two the same sum is $-1$ over each interval $\{i:d_i\ge\ell\}$, $\ell=1,2$, by the rise and fall at its endpoints. The two cases thus give $-2E^{-1}$ and $-E^{-1}-E^{-2}$, respectively. A term $-E^{-\ell}$ contributes $-\ell s$ to $w_\pi$.
\end{proof}

\subsection{The two contour variables}

With the markers of~\eqref{eq:def}, set $f(x)=\sum_i\theta_i x^{k_i}/k_i!$. The marking of a partition is the exponential of the sum of $f$ over its box weights. As before, the signed weight includes $(-1)^{|\pi|}$. Let $F$ be the unique polynomial with $F(0)=0$ and $F(x+1)-F(x)=f(x)$. Taking differences of successive powers proves existence and uniqueness and gives $\deg[\theta_i]F=k_i+1$. For integers $m,h\ge1$ set
\[
 g_h(x)=\frac{x+h}{x}\exp\big(F(x+h)-F(x)\big),\qquad
 G_{m,h}(x)=\prod_{i=0}^{m-1}g_h(x-it),\qquad
 a_{m,h}=\frac1{m^2t^2}-\frac1{h^2}.
\]
The exponential in $g_h$ marks the column with weights $x,x+1,\ldots,x+h-1$. Write $\Res_{x=z}$ for the coefficient of $(x-z)^{-1}$. For a hook interval $I=[-l,j+1)$ with $m=j+l+1$ let $W(I,h)$ be the signed, marked coefficient of $s$ of the hook stack, omitting $q^{mh}$. Lemma~\ref{lem:firstweight} gives
\[
 W(I,h)=a_{m,h}\Res_{x=jt}G_{m,h}(x).
\]
Indeed the change of $a$ along the symmetric variation has no effect on the first coefficient because the constant term vanishes identically. The central column of the product has residue $h\exp(F(h)-F(0))$.

For the interaction of two strips of heights $h\ge k>0$ and lengths $m,n>0$, write $u=mt$, $v=nt$ and put
\[
 R(z)=\frac{z(z+h-k)}{(z+h)(z-k)},\qquad
 T(z)=\frac{R(z)R(z-u+v)}{R(z-u)R(z+v)}.
\]
At degree $q^N$ take fixed radii $0<r_x<r_y<1/4$ and then take $|t|$ small enough that $2N|t|<\min(r_x,r_y-r_x)$. Write $\mathcal I_{x,y}$ for integration on $|x|=r_x$, $|y|=r_y$, both circles positively oriented, with measure $\mathrm{d}x\,\mathrm{d}y/(2\pi\mathrm i)^2$, where $\mathrm i^2=-1$. Define
\begin{equation}\label{eq:contour-two}
 \mathcal P=\sum_{\substack{h\ge k>0\\m,n>0}}
 \frac{q^{mh+nk}a_{m,h}a_{n,k}}{1+\one_{h=k}}\,
 \mathcal I_{x,y}\big[G_{m,h}(x)G_{n,k}(y)(T(x-y)-1)\big].
\end{equation}
For the residue calculation let $I=[p,r)$ and $I'=[p',r')$ have lengths $m,n$, respectively. Set
\[
 x_I=(r-1)t,\qquad y_{I'}=(r'-1)t,\qquad z=x_I-y_{I'} .
\]
The four arguments $z,z-u+v,z-u,z+v$ in $T(z)$ are $(r-r')t,(p-p')t,(p-r')t,(r-p')t$, respectively. Put $P_I=\sum_{i\in I}A_0^i$ and $S_h=\sum_{j=0}^{h-1}C^j$. We first evaluate the character at $s=0$ with all zero weights omitted. Lemma~\ref{lem:twotypes} supplies their contribution separately.

\begin{lemma}\label{lem:interval-products}
For the character $P_I S_h$, the signed product of the nonzero inverse Euler factors, including the marking, is $-W(I,h)$ if $0\in I$ and $-a_{m,h}G_{m,h}(x_I)$ otherwise. For $P_I S_h+P_{I'}S_k$ the mixed factor is $T(z)$ when the four endpoints are distinct.
\end{lemma}
\begin{proof}
The horizontal character in Lemma~\ref{lem:firstweight} specializes to $P_I-2+A_0^m+A_0^{-m}$, since $(2-A_0-A_0^{-1})P_IP_I^*=2-A_0^m-A_0^{-m}$. Each nonzero weight $w$ contributes $\mathcal B_h(w,0;1)=(w+h)/w$. At $w=0$, omission of the zero denominator gives $h$. Thus before marking the signed product is
\[
 h^{\one_{0\in I}-2}\left(1-\frac{h^2}{m^2t^2}\right)
 \prod_{\substack{i\in I\\i\ne0}}\frac{it+h}{it}.
\]
The first assertion follows by including the exponential factors and using the residue formula for $W(I,h)$ when $0\in I$.

For the mixed part insert $P_I S_h+P_{I'}S_k$ into $V$. Since $(C^{-1}-1)S_hS_k^*=\sum_{j=1}^k C^{-j}-\sum_{j=h-k}^{h-1}C^j$, this part is $H-C^{-1}H^*$ with
\[
 H=(A_0^p-A_0^r)(A_0^{-p'}-A_0^{-r'})
 \left(\sum_{j=1}^k C^{-j}-\sum_{j=h-k}^{h-1}C^j\right).
\]
For a positive endpoint term of additive weight $w$, pairing the vertical translates in $H$ with their dual terms in $-C^{-1}H^*$ gives
\[
 \prod_{j=1}^k\frac{-w+j-1}{w-j}
 \prod_{j=h-k}^{h-1}\frac{w+j}{-w-j-1}=R(w).
\]
The other endpoint signs give reciprocals. This proves the mixed-factor formula, which also holds when one interval is translated by a generic additive weight, since translation simply shifts each endpoint of that interval.
\end{proof}

The series $\mathcal P$ gives the order-two partitions in $[s^2]\mathcal Z$ and the subtraction $-([s]\mathcal Z)^2/2$, together with extra residues for $h=k$. Taking the $x$-residue first, the extra poles are double poles at $y=x-u$ and $y=x+v$.
The term $-1$ gives the subtraction by the residue formula for $W(I,h)$. For distinct heights the ordering counts each unordered pair once. For equal heights the sum still counts ordered pairs of lengths and is divided by two.

For the term containing $T$, fix $y$ on the outer circle. The only possible inner poles are $x=it$ for $0\le i<m$, since the poles of $T(x-y)$ lie outside the inner circle. Once this residue has been taken, the possible outer poles are $y=jt$ for $0\le j<n$ and $y=x-u,x+v$. All other poles have a nonzero integral displacement as $t\to0$. At $y=x-u$ and $y=x+v$, respectively, $y/t<0$ and $y/t\ge n$, so neither coincides with a pole of $G_{n,k}$.

The inner pole fixes $I$ by $x=x_I$ and forces $0\in I$. For $h>k$ the exchange rule for the first strip makes the new entries at $p-1$ and $r-1$ equal to zero and one, respectively. Thus the second interval either contains zero with $p'\ne p$, $r'\ne r$, or extends the first at one end with $r'=p$ or $p'=r$. The extensions correspond to $y=x-u$ and $y=x+v$, respectively.
If both intervals contain zero, the two minus signs in Lemma~\ref{lem:interval-products} cancel. Repeated starts or ends give a zero numerator. For $h>k$ each allowed pair occurs once with vanishing factor $s^2$ by Lemma~\ref{lem:twotypes}. For $h=k$ the two rises of the final content counts determine two distinct starts at or to the left of zero. The two falls determine two distinct ends strictly to its right. Both matchings and both orders give it, since the two exchanges use disjoint positions. The factor $4/2=2$ in~\eqref{eq:contour-two} agrees with the multiplier of $s^2$.

At an extension with $h>k$, let $w$ be the vanishing argument of the singular reciprocal endpoint factor. In the product for $R(w)$ the only vanishing numerator is $-w$ at $j=1$. Omitting it and taking the reciprocal gives
\[
 \left(\lim_{w\to0}\frac{R(w)}{-w}\right)^{-1}=\frac{hk}{h-k}.
\]
Writing $y$ as the pole position plus $\eta$, we have $w=-\eta$ for either extension and hence
\[
 1/R(-\eta)=\frac{hk}{(h-k)\eta}+O(1).
\]
The first interval contributes $-W(I,h)$ and the second contributes $-a_{n,k}G_{n,k}(y)$ evaluated at the extension. Thus the outer residue restores exactly the required product, the vanishing factor being $s^2$. If $h=k$, then $R(w)=w^2/(w^2-h^2)$ instead. The resulting double poles correspond to adjacent intervals whose union contains zero only once. They do not represent a change of diagonal length two.

\subsection{Cancellation at equal heights}

Let $\mathcal E$ denote these extra residues, including the factor $1/2$. Let $\mathcal S$ be the contribution of all single hook stacks to $[s^2]\mathcal Z$. As every nonempty partition has positive order, we have
\[
 [s^2]\log\mathcal Z=\mathcal S-\mathcal E+\mathcal P .
\]

We compute $\mathcal S-\mathcal E$ one hook at a time.

\begin{lemma}\label{lem:cut}
For $h\ge1$ put $T_h(z)=\sum_{p=1}^h(z+p)^{-1}$. Then
\[
 \mathcal S-\mathcal E
 =\sum_{m,h>0}q^{mh}\sum_{I}W(I,h)
 \left(\sum_{i\in I}T_h(it)+
 \sum_{p=1}^h(2-\one_{p=h})\left(\frac{p}{p^2-m^2t^2}-\frac1p\right)\right),
\]
where $I$ runs over the $m$ intervals of length $m$ containing zero.
\end{lemma}
\begin{proof}
For a hook interval $I$ of length $m$, a cut between consecutive contents splits $I$ into $I_1$ containing zero and $I_2$ disjoint from zero. Fix a common height $h$. Translate the weights of $I_2$ by $\eta$, keeping those of $I_1$ fixed. The horizontal character and the corresponding quadratic expression are
\[
 Q(\eta)=P_{I_1}+\exp(\eta)P_{I_2},\qquad
 U(\eta)=Q(\eta)-(2-A_0-A_0^{-1})Q(\eta)Q(\eta)^*.
\]
Let $M(\eta)$ be the product obtained from $U(\eta)$ by taking the factor $(z+h)/z$ for a weight $z$, with its signed multiplicity, and the factor $h$ for an identically zero weight. Include the marking of both intervals, translating the second one as above. All logarithmic derivatives below are quotients of the derivative by the function.

For each cut, the corresponding extra residue before multiplication by $q^{mh}/2$ is
\[
 \Res_{\eta=0} M(\eta)=W(I,h)
 \left.\frac{\mathrm{d}}{\mathrm{d}\eta}\log\big(\eta^2 M(\eta)\big)\right|_{\eta=0}.
\]
The logarithmic derivative on the right comes entirely from the marking and the weights with nonzero horizontal exponent.
In~\eqref{eq:contour-two} use the two lengths $|I_1|,|I_2|$ in that order. After the inner residue for $I_1$, the outer integrand from the term containing $T$ is $M(\eta)$ by Lemma~\ref{lem:interval-products}. Indeed the two minus signs of the separate products cancel, and the displacement of the second endpoint is $\eta$. The subtracted term is regular there. Each cut occurs once, since only $I_1$ contains zero and the position of $I_2$ specifies which double pole to take.

In $U(\eta)$ the block of horizontal exponent zero is $-3+\exp(\eta)+\exp(-\eta)$. In fact $Q(\eta)$ gives one, the two separate quadratic terms give $-2$ each and the single adjacency gives the two cross terms. Thus in $\eta^2 M(\eta)$ this block contributes
\[
 h^{-3}(\eta^2-h^2).
\]
Its value at zero is $-1/h$ and its derivative there vanishes. All other factors at zero are those of the full hook. Thus $\eta^2M(\eta)$ is regular at zero with value $W(I,h)$, since the zero block of the first-order hook coefficient contributes $-1/h$. Its linear coefficient is the residue, and the even zero block contributes nothing to the logarithmic derivative.

Fix $I,h$ and write
\[
 Q_s=\sum_{i\in I}A_0^i\exp(|i|s/2),\qquad
 \beta_s=(1-\exp(-t-s/2))(1-\exp(t-s/2)),\qquad
 U_s=Q_s-\beta_s Q_sQ_s^* .
\]
Here $Q_s$ is the horizontal hook character. A dot denotes differentiation at $s=0$ of the formal exponentials with $A_0$ fixed. Apply $\mathcal B_h(z,s;1)$ of Lemma~\ref{lem:firstweight} to the weights of $U_s$, divide the resulting product by $s$ and include the marking. Its constant term $W(I,h)$ is a unit in the marker algebra over $\Q(t)$. Its logarithmic derivative at zero times $W(I,h)$ is therefore the signed, marked coefficient of $s^2$ before division.

The block of horizontal exponent zero in $U_s$ is $-\exp(-s)$ by the hook calculation. It contributes $-H_{h-1}$ to the logarithmic derivative, where $H_j=\sum_{p=1}^j1/p$ and $H_0=0$ in this proof. This uses the product formula for $\mathcal B_h(-s,s;1)^{-1}/s$. For $i\ne0$ let $\mu_i=[A_0^i]U_s|_{s=0}$ and $\nu_i=[A_0^i]\dot U_0$. Differentiating the factors of weight $it+\alpha s$ and grouping them by $i$ gives
\[
 \mu_i T_h(it)+\nu_i b_h(it),\qquad b_h(z)=\frac1{z+h}-\frac1z.
\]
Indeed the explicit $s$ in the numerator contributes $T_h$, and the derivative through the argument contributes $\alpha b_h$.

The symmetric choice of $a,b$ gives the identity
\[
 \dot Q_0=\frac12\sum_{i\in I}|i|A_0^i
         =\frac12\sum_{\text{cuts of }I}P_{I_2}.
\]
Indeed there are exactly $|i|$ cuts between $i$ and zero. Thus $\dot Q_0$ is half the sum of the translation derivatives of the cut characters above. The same linear relation holds for the derivative of $Q_sQ_s^*$ by the product rule and for the logarithmic derivative of the marking by linearity in the velocities of the columns. Thus subtracting $\mathcal E$ with its factor $1/2$ cancels the variation of the marking and precisely the part of $\nu_i b_h(it)$ coming from $Q_s$ for each $i\ne0$.

The contribution of $\dot\beta_0$ to $\dot U_0$ is $(2-A_0^m-A_0^{-m})/2$, since $\dot\beta_0=-\beta_0/2$. Only the exponents $\pm m$ in this expression enter the noncentral terms. Using $U_s|_{s=0}=P_I-2+A_0^m+A_0^{-m}$, we are left with the multiplier
\[
 -H_{h-1}+\sum_{i\ne0}\mu_iT_h(it)
       -\tfrac12\big(b_h(mt)+b_h(-mt)\big).
\]
The terms at $\pm m$ give $\sum_{p=1}^h2p/(p^2-m^2t^2)-h/(h^2-m^2t^2)$. Including $i=0$ in the interval sum costs $H_h$, and $H_h+H_{h-1}=\sum_{p=1}^h(2-\one_{p=h})/p$. This proves the formula.
\end{proof}

\subsection{Centering the strips}\label{sec:finite}

For the rest of the appendix write $S=\mathcal S-\mathcal E$ and $T=\mathcal P$. Thus $B(t)=[S+T]_\theta$. We retain the whole marker algebra in all products and take $[\cdot]_\theta$ only at the end. To distinguish the two heights from the two widths, relabel $(h,k,m,n)$ in~\eqref{eq:contour-two} as $(d,e,n,m)$. Put $u=nt$, $v=mt$, and use $H$ for the height of a single strip. In this calculation $V(x)=\log x+F(x)$ and $\partial=\partial_x$. Define
\begin{align*}
 W_u(x)&=\frac{\sinh(u\partial/2)}{\sinh(t\partial/2)}V(x)=\Lambda_u(x)+B_u(x)\,,\\
 U(d,n;x)&=\exp\big(W_u(x+d)-W_u(x)\big)\,,
\end{align*}
where $\Lambda_u$ and $B_u$ come from $\log x$ and $F(x)$, respectively. For $n>0$ the operator is the sum of shifts by $((n-1)/2-i)t$, $0\le i<n$. Thus $U(d,n;x)=G_{n,d}(x+(n-1)t/2)$. Only derivatives of the logarithm and exponentials of its differences occur in the integrands, which are rational at each marker monomial. For signed widths we use the operator expansion at infinity. In particular $W_{-u}=-W_u$. For $\epsilon=\pm1$ the addition law for $\sinh$ gives
\begin{equation}\label{eq:widthaddition}
 W_{u+v}(x)=W_u(x-\epsilon v/2)+W_v(x+\epsilon u/2)\,.
\end{equation}

Write $\operatorname{res}_0$ for the sum of residues at the poles tending to zero as $t\to0$, and $\trc_x$ for the coefficient $[x^{-1}]_\infty$ in the expansion at infinity, with positive sign. Both operators act on the entire expression to their right. They agree for a rational function whose finite poles are all in this cluster. Put
\begin{equation*}
 A(d,u)=1/u^2-1/d^2,\qquad r_j(u)=j/(j^2-u^2)-1/j\,.
\end{equation*}
A prime denotes differentiation in the displayed argument. By Lemma~\ref{lem:cut},
\begin{equation}\label{eq:finiteS}
 S=\sum_{H,n>0}q^{Hn}A(H,u)\operatorname{res}_0
 \left[U(H,n;x)\sum_{j=1}^H\big(\Lambda'_u(x+j)+(2-\one_{j=H})r_j(u)\big)\right]\,.
\end{equation}
Indeed the pole $x=(r-(n-1)/2)t$ for $0\le r<n$ represents $I=[r-n+1,r+1)$, and there $\Lambda'_u(x+j)=\sum_{i\in I}(j+it)^{-1}$.

For the pair of strips set
\begin{equation*}
 \alpha=(u+v)/2,\qquad \beta=(u-v)/2,\qquad
 a(z)=\frac{z^2-\beta^2}{z^2-\alpha^2}\,,
\end{equation*}
\begin{equation*}
 K(z)=A(d,u)A(e,v)\left(\frac{a(z)a(z+d-e)}{a(z-e)a(z+d)}-1\right)\,.
\end{equation*}
In~\eqref{eq:contour-two} replace the old variables by $x+(n-1)t/2$ and $y+(m-1)t/2$. With $z=x-y$, the old interaction becomes $R(z+\beta)R(z-\beta)/(R(z-\alpha)R(z+\alpha))$, using $R$ with heights $d,e$. Factoring its four linear ratios gives the quotient in $K$. For sufficiently small $|t|$ the translated contours deform back to the original circles without crossing a pole, since the radii and their difference are fixed. Thus
\begin{equation}\label{eq:finiteT}
 T=\sum_{d\ge e>0,\,n,m>0}\frac{q^{dn+em}}{1+\one_{d=e}}\,
 \mathcal I_{x,y}\big[U(d,n;x)U(e,m;y)K(x-y)\big]\,.
\end{equation}

\subsection{Partial fractions and the first diagonal}

We now integrate in $y$ first. The poles of the kernel give translated products of strips, some of which have to be cut again to restore the order of the heights.

For a Laurent series at infinity bounded above, let $\proj$ take its polynomial part. Polynomial projection commutes with translation of the argument, and $\trc_x$ is translation invariant. Let $b_1$ negate $(d,n)$, let $b_2$ negate $(e,m)$ and use $-$ for their product. A superscript $s$ exchanges the two pairs. These operations act on the summand, leaving the range and the factor $q^{dn+em}$ fixed. Write $U_1(x)=U(d,n;x)$ and $U_2(x)=U(e,m;x)$. Then $U_1^{b_1}(x)=U_1(x-d)$, and likewise $U_2^{b_2}(x)=U_2(x-e)$. At infinity the difference in the exponent of $U$ cancels the undifferentiated logarithm. After substituting $u=nt$ its coefficients are polynomials in $d,n,t$ by expansion of the shift operators. The unmarked part of the exponent has strictly negative powers of $x$, and the other part is nilpotent. Thus each Laurent coefficient of $U$ requires only finitely many operations.

The residue of $K(z)$ at $z=\alpha$ is
\begin{equation*}
 c(d,e,u,v)=\frac{(d-u)(e+v)(d-e+u)(d-e+v)(d+u+v)(-e+u+v)}
 {deuv(d-e)(d+v)(u-e)(u+v)(d-e+u+v)}.
\end{equation*}
Write $c_\epsilon=c(d,e,\epsilon u,\epsilon v)$ for $\epsilon=\pm1$. The identities
$K^{b_1}(z)=K(z-d)$ and $K^{b_2}(z)=K(z+e)$ give the poles and residues listed in Table~\ref{tab:poles}.
\begin{center}
\tabtitle{tab:poles}{Poles and residues of $K(z)$ for generic parameters}
\(\displaystyle
 \begin{array}{c|c}
 z&\operatorname{res}\\\hline
 \epsilon\alpha&c_\epsilon\\
 -d+e-\epsilon\alpha &c_\epsilon^-\\
 -d-\epsilon\beta&c_\epsilon^{b_1}\\
 e+\epsilon\beta&c_\epsilon^{b_2}
 \end{array}
\)
\end{center}
Collisions always mean the limit of the entire cluster. The contour expression remains regular at those collisions.

Define the following two expressions, summing over $\epsilon=\pm1$.
\begin{align*}
 D_*&=-\sum_\epsilon c_\epsilon\,\trc_x U_1(x)(\proj U_2)(x-\epsilon\alpha)\,,\\
 J&=D_*-D_*^s=-\sum_\epsilon c_\epsilon\,\trc_x U_1(x)U_2(x-\epsilon\alpha)\,.
\end{align*}
For the last equality use $c^s_\epsilon=-c_{-\epsilon}$, translate $x$ in the swapped term and observe that a product of two strictly negative parts has order at most $x^{-2}$. In the following sums $\sum_{\rm all}$ includes the factor $q^{dn+em}$ over all positive $d,e,n,m$, and $\sum_>$ and $\sum_=$ impose $d>e$ and $d=e$, respectively.

\begin{lemma}\label{lem:finitecut}
Define $E_0$ by
\begin{align*}
 E_0={}&\sum_{H,n>0}q^{Hn}A(H,u)\sum_{j=1}^{H-1}
    \operatorname{res}_0 U(H,n;x)\\[-2pt]
 &\hspace{9mm}\cdot\big(W'_u(x+H)-W'_u(x+j)-2(r_j+r_{H-j}-r_H)\big)\,,
\end{align*}
where $r_l=r_l(u)$ and the multiplier on the second line is inside the residue. Then
\begin{equation}\label{eq:cutfinite}
 T=E_0+\sum_>(D_*^-+D_*^s)+\tfrac12\sum_=(D_*+D_*^-)+\sum_{\rm all}D_*^{b_1}\,.
\end{equation}
\end{lemma}
\begin{proof}
For a pole at $z=z_0$, integrate $U_2(y)/(x-y-z_0)$ on the outer circle. The polynomial part gives $-(\proj U_2)(x-z_0)$ if $x-z_0$ is inside and zero otherwise. The strictly negative part divided by $x-y-z_0$ is $O(y^{-2})$ at infinity. Its integral is zero if $x-z_0$ is inside and otherwise equals the negative of the omitted residue, namely $U_2(x-z_0)-(\proj U_2)(x-z_0)$. Combining the parts gives
\begin{equation*}
 -(\proj U_2)(x-z_0)+\one_{\{|x-z_0|>r_y\}}U_2(x-z_0)
\end{equation*}
for the integral. The first term integrates against $U_1$ by taking $\trc_x$. After translation the four rows of Table~\ref{tab:poles} give $D_*,D_*^-,D_*^{b_1},D_*^{b_2}$, respectively. For $d>e$ the first two rows give $D_*+D_*^-$ and the additional term
\begin{equation*}
 \sum_\epsilon c_\epsilon^- \operatorname{res}_0 U_1(x)U_2(x+d-e+\epsilon\alpha).
\end{equation*}
At $d=e$ both rows give poles inside the outer circle, so only the regular limit of $(D_*+D_*^-)/2$ occurs. The last two rows can be combined by exchanging the two pairs, because each pole is separated from the small contours and the contour order does not matter for these partial fractions. Their sum over all heights is
\begin{equation*}
 \sum_{\rm all} \left(D_*^{b_1}+
 \sum_\epsilon c_\epsilon^{b_1}\operatorname{res}_0 U_1(x)U_2(x+d+\epsilon\beta)\right).
\end{equation*}

To compute the last displayed residues put $d=j$, $e=k$, $H=j+k$. For $n>m$ the product $U_1(x)U_2(x+j+\epsilon\beta)$ equals
\begin{equation*}
 U(j,n-m;x-\epsilon v/2) U(H,m;x+\epsilon\beta),
\end{equation*}
by splitting the horizontal shifts of the first product. The two arguments differ by $-\epsilon u/2$. All poles lie in the cluster at zero, so we may take the coefficient at infinity. For $m>n$ the product equals
\begin{equation*}
 U(H,n;x) U(k,m-n;x+j-\epsilon v/2).
\end{equation*}
Both identities follow by splitting the longer row of shifts using~\eqref{eq:widthaddition} and combining the columns of equal horizontal position. For the coefficients, direct substitution gives
\begin{equation*}
 c(-j,k,-u,v)=-c(j,H,v-u,-v)=-c(-H,-k,u,v-u).
\end{equation*}
These equalities persist after multiplying both widths by $\epsilon$. Consequently the $n>m$ part yields $\sum_> J^s$ and the $m>n$ part cancels the extra full-product term from the second row. Explicitly, for $n>m$ the new descending pair of heights and their multiplicities are $(H,j,m,n-m)$, with $jn+km=Hm+j(n-m)$. For $m>n$ use $(H,k,n,m-n)$ and $jn+km=Hn+k(m-n)$. Both maps are bijective onto the strict domain. In the latter case the product has a displaced cluster and the local residue is taken before cancellation.

At $m=n$ the two poles in the third row coalesce. Holding the two functions fixed and varying the kernel width $v$ gives
\begin{equation*}
 c(-j,k,-u,v)=-A(H,u)\left(\frac1{v-u}+b(u)\right)+O(v-u).
\end{equation*}
Indeed the pole coefficient is $-A(H,u)$, and the logarithmic derivative of $(v-u)c(-j,k,-u,v)$ there is $b(u)$ given by
$1/(u-H)-(1/j+1/k-1/H)+1/(k+u)-1/(u-j)-1/u$.
The even part of $b(u)$ is $r_j+r_k-r_H$. For a function $g$ regular near $x+j$, this gives
\begin{equation*}
 \sum_{\epsilon=\pm1} c(-j,k,-\epsilon u,\epsilon v)g(x+j+\epsilon\beta)
 \longrightarrow A(H,u)\left(g'(x+j)-2(r_j+r_k-r_H)g(x+j)\right).
\end{equation*}
All $r$'s have argument $u$. Here $g$ is the second strip function held fixed as the two kernel poles merge. At $m=n$ concatenation gives $U(j,n;x)U(k,n;x+j)=U(H,n;x)$, and the logarithmic derivative of the second strip is $W'_u(x+H)-W'_u(x+j)$. Thus the equal widths contribute $E_0$. In the strict sum the addition of $J^s=D_*^s-D_*$ replaces $D_*$ by $D_*^s$, proving~\eqref{eq:cutfinite}.
\end{proof}

\subsection{Removing the height ordering}

Write $E,O$ as subscripts for the even and odd parts under simultaneous sign reversal of both pairs. Write $D_{*,ee}$ for the average of $D_*$ over the four choices $1,b_1,b_2,-$. For a function of $(d,e,n,m)$ use superscripts $i$ and $\tau$ for precomposition by the involutions
\begin{equation*}
 i(d,e,n,m)=(n+m,n,e,d-e),\qquad
 \tau(d,e,n,m)=(d,d-e,n+m,-m)\,.
\end{equation*}
Here $i$ conjugates a partition with two distinct part sizes, and $\tau=i s i$.

\begin{lemma}\label{lem:finiteconj}
With zero widths interpreted by continuation at infinity,
\begin{equation}\label{eq:finalt}
 T=E_0+2\sum_{\rm all} D_{*,ee}+\tfrac12\sum_=J_O^i.
\end{equation}
\end{lemma}
\begin{proof}
Pair the strict and reversed orders in~\eqref{eq:cutfinite}. As $D_*^-+D_*^s-D_{*,E}-D_{*,E}^s=-J_O$, the part after $E_0$ becomes
\begin{equation*}
 \sum_{\rm all}(D_{*,E}+D_*^{b_1})-\sum_>J_O.
\end{equation*}
The map $i$ preserves the strict domain and its $q$ exponent since $(n+m)e+n(d-e)=dn+em$. We claim $J^{-\tau}=-J$. In fact
\begin{equation*}
 c(-d,e-d,-u-v,v)=-c(d,e,-u,-v).
\end{equation*}
In the trace for $J^{-\tau}$ put $Y=x-d$. By~\eqref{eq:widthaddition} its product satisfies
\begin{equation*}
 U(d,n+m;Y)U(e-d,m;Y+d+\epsilon u/2)
 =
 U(d,n;Y-\epsilon v/2)U(e,m;Y+\epsilon u/2).
\end{equation*}
Translate by $\epsilon v/2$ and reverse the sign of $\epsilon$ in the pole sum to obtain $J^{-\tau}=-J$. The shift identities hold for signed widths by the operator expansion. Hence $J_O^\tau=J_O$. Since $J_O^i$ is invariant under the swap, we have
\begin{equation*}
 \sum_>J_O=\tfrac12\left(\sum_{\rm all}J_O^i-\sum_=J_O^i\right).
\end{equation*}
The zero last width in the diagonal term will be evaluated below. Also $i(d,e,n,m)$ equals $s\tau(n,-m,d,-e)$. Thus $J_O^i=-J_O(n,-m,d,-e)$ by antisymmetry under the swap and invariance under $\tau$. Interchanging the positive height and multiplicity variables gives
\begin{equation*}
 \sum_{\rm all}J_O^i=-\sum_{\rm all}J_O^{b_2}=2\sum_{\rm all}D_{*,O}^{b_1}.
\end{equation*}
The last equality uses $J_O=D_{*,O}-D_{*,O}^s$ and $D_{*,O}^{b_2}=-D_{*,O}^{b_1}$. Now $D_{*,E}+D_*^{b_1}-D_{*,O}^{b_1}=2D_{*,ee}$, as required. No isolated $D_*$ at $d=e$ is used here. The entire combination $D_*+D_*^-$ is regular there by coalescence of the first two rows, and $D_*^{b_1},D_*^{b_2}$ are regular at $n=m$ by coalescence within each of the two other rows.
\end{proof}

\subsection{The second diagonal}

On $d=e$ the transformed indices are $(H,j,N,0)$ with $H=n+m$, $j=n$, $N=d$. Rename $N$ as $n$ and set $k=H-j$, $u=nt$. One has
\begin{equation*}
 c(H,j,u,v)=A(H,u)(v^{-1}+b_0(u))+O(v),
\end{equation*}
where
\begin{equation*}
 b_0(u)=1/(H+u)+(1/j+1/k-1/H)-1/(k+u)+1/(u-j)-1/u,
\end{equation*}
whose even part is $r_H-r_j-r_k$. Here we continue the whole trace, including $U_2$, in the width $v$. This differs from the collision in Lemma~\ref{lem:finitecut}, where only the kernel varied. At zero width $U_2=1$ and its $v$ derivative is
\begin{equation*}
 Y(x)=\frac{\partial}{2\sinh(t\partial/2)}(V(x+j)-V(x)).
\end{equation*}
The difference $Y(x+u/2)-Y(x-u/2)$ is $W'_u(x+j)-W'_u(x)$. In the $\epsilon$ summand of $J$ the residue uses the width $\epsilon v$ while $U_2$ uses $v$. The poles in $1/v$ therefore cancel and the derivatives of the shifted $U_2$ give the preceding difference. We obtain
\begin{equation*}
 J(H,j,n,0)=A(H,u)[x^{-1}]_\infty U(H,n;x)
      \left(W'_u(x+j)-W'_u(x)+2(r_j+r_k-r_H)\right).
\end{equation*}
By translation and the vanishing residue of $U'(H,n;x)$, simultaneous sign reversal gives $-J(H,H-j,n,0)$. Thus the sum over $j$ of $J_O$ equals that of $J$.

For fixed $H,n$ abbreviate $w_l=W'_u(x+l)$ and $R_0=\sum_{j=1}^{H-1}r_j(u)$. Adding~\eqref{eq:finiteS} and $E_0$ gives, apart from $q^{Hn}A(H,u)$, the local residue of $U(H,n;x)$ times
\begin{equation*}
 H w_H-\sum_{j=1}^H B'_u(x+j)-2R_0+(2H-1)r_H\,.
\end{equation*}
Here the term with $w_H$ includes the endpoint $\Lambda'_u(x+H)$. Replace $w_H$ by $w_0$ under this residue since their difference times $U$ is $U'$. All remaining poles now lie in the cluster at zero, so we can take $\trc_x$. Half the diagonal in~\eqref{eq:finalt} adds the multiplier
\begin{equation*}
 \tfrac12\sum_{j=1}^{H-1}(w_j-w_0)+2R_0-(H-1)r_H\,.
\end{equation*}
Using $A(H,u)H r_H=1/H^2$ and once more the derivative identity at the endpoint, we find
\begin{align*}
 &S+E_0+\tfrac12\sum_=J_O^i\\
 &\quad=\sum_{H,n>0}q^{Hn}\trc_x U(H,n;x)
 \left[\frac1{H^2}+\frac{A(H,u)}{2}
 \left(H w_0+\sum_{j=1}^H (\Lambda'_u(x+j)-B'_u(x+j))\right)\right].
\end{align*}

Translate $x$ to the vertical midpoint and put
\begin{equation*}
 G(H,u;x)=\frac{2\sinh(H\partial/2)\sinh(u\partial/2)}{\sinh(t\partial/2)}V(x),\qquad
 \mathcal U=\exp G,\qquad h(z)=(z/2)\coth(z/2).
\end{equation*}
Write $G_{\log},G_F$ for the two summands of $G$. The first derivative term $H W'_u(x)$ can be evaluated at the average of the endpoints, giving $H\partial_H G$. In the sum involving $\Lambda'_u-B'_u$ switching to half endpoints would add half of $(\Lambda'_u-B'_u)(x)-(\Lambda'_u-B'_u)(x+H)$. The derivative identity for $U$ involves the sum of the two constituents, so we retain the endpoint correction and use
\begin{equation*}
 \sum_{j=1}^H (\Lambda'_u-B'_u)(x+j-H/2)
 =\left(h(\partial)+\partial/2\right)(G_{\log}-G_F).
\end{equation*}
The last identity follows from the finite geometric series with the right endpoint included. The term $\partial/2$ accounts for this endpoint. Consequently the coefficient multiplying $q^{Hn}$ inside the sum is
\begin{equation}\label{eq:midpoint}
 [x^{-1}]_\infty
 \left[\mathcal U/H^2+\tfrac12 A(H,u)H\partial_H \mathcal U
 +\tfrac12 A(H,u)\mathcal U\left(h(\partial)+\partial/2\right)(G_{\log}-G_F)\right].
\end{equation}

\subsection{The remaining double sum}\label{sec:appfactor}

We now evaluate the remaining average in~\eqref{eq:finalt} by summing over all poles of the kernel. More precisely
\begin{equation}\label{eq:kernel}
 4D_{*,ee}=-[x^{-1}]_\infty U_1(x)[z^{-1}]_\infty K(z)(\proj U_2)(x-z).
\end{equation}
To see~\eqref{eq:kernel}, observe that each row of Table~\ref{tab:poles} produces one of the four signed transforms after translating $x$. Since $(\proj U_2)(x-z)$ is polynomial, this equality includes all collisions by continuation. Translate both variables to the vertical midpoints, writing $x$ for the first midpoint and $z$ for their difference. The expression becomes
\begin{equation*}
 -[x^{-1}]_\infty \mathcal U(d,u;x)[z^{-1}]_\infty
 A(d,u)A(e,v)\left(\mathcal T(z)-1\right)(\proj\mathcal U(e,v))(x-z),
\end{equation*}
where
\begin{equation*}
 \mathcal T(z)=
 \prod_{\lambda,\mu,\rho,\sigma=\pm1}
 \left(1+\frac{\lambda d+\mu e+\rho u+\sigma v}{2z}\right)^{\lambda\mu\rho\sigma}.
\end{equation*}
This follows by factoring the four quadratics of $a$ after the shift $z\mapsto z-(d-e)/2$. The product $\mathcal T$ is symmetric in $d,e,u,v$ and equals one whenever any of these four variables vanishes. Hence each coefficient of $\mathcal T-1$ is divisible by $deuv$. The coefficient of $z^{-l}$ is homogeneous of degree $l$, so the expansion starts at order $z^{-4}$ or later. We may replace each exponential by its difference from one. Indeed the first residue needs a negative power of $x$, and the inner residue requires a positive power of $z$ from the polynomial factor.

\subsection{Polynomiality and weights}\label{sec:appweight}

\begin{proof}[Proof of Proposition~\ref{prop:normal}]
By~\eqref{eq:finalt}, $B(t)$ is obtained by extracting the full marker from the sum of~\eqref{eq:midpoint} over $H,n$ with weight $q^{Hn}$ and twice the sum of $D_{*,ee}$ over all four indices. We estimate both contributions after multiplication by $t^2$.

Before substituting $u=nt,v=mt$ use independent formal variables $H,u,t$ in the one-factor expression and $d,e,u,v,t$ in the two-factor expression. All residues at infinity require finitely many terms, since the insertion labels are nilpotent and the logarithmic part of $G$ is strictly negative at infinity. Every factor of $G(H,u)$ has powers of $H,u$ at least one and power of $t$ at least $-1$. The same holds for its logarithmic and polynomial constituents separately. Thus any nonzero full-label term in the one-factor residue uses $p\ge2$ such factors, since a single polynomial constituent has no residue. Multiplication by $t^2$ gives monomials
\begin{equation*}
 t^c H^a u^b,\qquad a,b\ge p-2,\quad c\ge 2-p.
\end{equation*}
They are even under $(H,u)\mapsto(-H,-u)$. Equal powers cancel after combining the terms. The last term in~\eqref{eq:midpoint} is antisymmetric in $H,u$. For the other two, writing $\mathcal U_{a,b}$ for the corresponding coefficient of the symmetric exponential, the equal-power coefficient is
\begin{equation*}
 \mathcal U_{a+2,a}+\tfrac12\left(a\mathcal U_{a,a+2}-(a+2)\mathcal U_{a+2,a}\right)=0.
\end{equation*}
Giving $x,H,u,t$ degree one, each insertion has degree at most $k_i+1$ in $G$ by the degree of $F$. The logarithmic term has degree zero, since the undifferentiated logarithm cancels. All further $\partial$'s decrease degree. The factor $t^2$ offsets the degree $-2$ of $A$ or $H^{-2}$ and the residue adds one. Hence $a+b+c\le D+r+1$. After substituting $u=nt$, one has $b+c\ge0$ and $\max(a,b)\le a+b+c$, since $c+\min(a,b)\ge0$.

In the two-factor case, let $p_1,p_2\ge1$ count the two groups of factors. The extra factor $deuv$ in $\mathcal T-1$ gives monomials after multiplication by $t^2$ of the form
\begin{equation*}
 t^c d^{a_1}u^{b_1}e^{a_2}v^{b_2},\qquad
 a_i,b_i\ge p_i-1,\qquad c\ge 2-p_1-p_2.
\end{equation*}
The centered expression is even under simultaneous negation of $(d,u)$ and, independently, of $(e,v)$. It is antisymmetric under $d\leftrightarrow u$ and under $e\leftrightarrow v$, by the symmetry of the exponentials and the two factors $A$. Thus $a_i-b_i$ is even and nonzero for each $i$. Giving $x,z,d,e,u,v,t$ degree one, the two residues add two and $t^2A(d,u)A(e,v)$ has degree $-2$. Since $c+\sum_i\min(a_i,b_i)\ge0$, we obtain
\begin{equation*}
 \sum_i\max(a_i,b_i)\le c+\sum_i(a_i+b_i)\le D+r,
\end{equation*}
and $c+b_1+b_2\ge0$.

For every pair of exponents obtained in either case,
\begin{equation*}
 \sum_{d,n>0}d^a n^b q^{dn}
 =(q\partial_q)^{\min(a,b)}L_{|a-b|+1},
\end{equation*}
of weight $\max(a,b)+1$. In the double sum this formula applies to each pair separately because~\eqref{eq:finalt} has removed the ordering. The bounds just proved give weight at most $D+r+2$ in either case. After $u=nt$ and $v=mt$ all powers of $t$ are nonnegative. For a fixed marker monomial all traces use finitely many coefficients, so the expansions involve only finitely many such powers and Lambert series. Applying~\eqref{eq:triangular} and then~\eqref{eq:jetformula} proves the proposition.
\end{proof}

\section{One insertion in arbitrary degree}\label{sec:positive}
Corollary~\ref{th:criterion} shows that two insertions can violate the bound even when the three tangent weights sum to zero. We now show that one insertion of positive index, together with any number of rank insertions, always satisfies it under this hypothesis.

On the plane $a+b+c=0$ of function weights, let $a,b$ be independent and introduce a formal variable $t$. Set $A=\mathrm{e}^{at}$, $B=\mathrm{e}^{bt}$, $C=\mathrm{e}^{ct}$ and $(x;q)_\infty=\prod_{m\ge0}(1-xq^m)$. We write $\OO$ for the equivariantly trivial line. Restriction to this plane is understood coefficientwise as in Section~\ref{sec:vertex}.
\begin{proposition}\label{th:positive}
The one-point series
\begin{equation*}
 M(t)=\sum_{k\ge0}t^k\langle\ch_k(\OO^{[n]})\rangle_{\C^3}
\end{equation*}
satisfies
\begin{equation}\label{eq:product}
 1-(1-A)(1-B)(1-C)M(t)
 =\prod_{R=A,B,C}\frac{(q/R;q)_\infty}{(qR;q)_\infty}\,.
\end{equation}
The coefficient of $t^k$ in $M(t)$ belongs to $\Q[a,b]\otimes_\Q\cV_{k+3}^+$. Adjoining $m\ge0$ rank insertions to the connected series for $\ch_k$ raises the bound to $k+3+m$.
\end{proposition}

Let $A,B$ be independent multiplicative variables and set $C=(AB)^{-1}$. Using the unmarked expectation $\E$ of Section~\ref{sec:vertex}, define
\begin{equation*}
 P=(1-A)(1-B)(1-C),\qquad
 M=\E\sum_{(u,v,l)\in\pi} A^u B^v C^l \,.
\end{equation*}
The substitution $A=\mathrm{e}^{at}$, $B=\mathrm{e}^{bt}$, $C=\mathrm{e}^{ct}$ with $a+b+c=0$ sends $M$ to $M(t)$, since the exponential of each box weight generates its Chern character components. For the slice indexed by $v\in\Z$ put $W_v=A^{v_+}B^{v_-}$, where $v_\pm=\max(\pm v,0)$. By~\eqref{eq:slicebox} its contribution to $M$ is $W_v\E\sum_{(r,s)\in\lambda_v} C^{s-r}$.

\subsection{One diagonal slice}
For slice $v$ take two alphabets $\alpha,\beta$ given by
\begin{equation}\label{eq:alph}
 \alpha_i=q^{1+v_-+i},\qquad \beta_i=q^{v_++i}\qquad (i\ge0)\,.
\end{equation}

Write $s_\lambda$ and $s_{\nu/\lambda}$ for the Schur and skew Schur functions. The weight of $\lambda_v=\lambda$ is proportional to $s_\lambda(\alpha)s_\lambda(\beta)$. Indeed, for $v\ge0$ each box of the central shape enters at some $i\le0$ and leaves after $j\ge0$, contributing $q^{1-i}q^j$. By branching along the horizontal strips of Section~\ref{sec:vertex}, the part after $v$ gives $s_\lambda(\beta)$. With $Y'=(1,q,\ldots,q^{v-1})$ (empty for $v=0$), summing over central shapes $\nu$ gives
\[
 \sum_\nu s_\nu(\alpha)s_{\nu/\lambda}(Y')
 =s_\lambda(\alpha)\prod_{i\ge0,\,0\le j<v}(1-\alpha_iq^j)^{-1}
\]
by the skew Cauchy identity. For $v<0$ reverse the chain and multiply the resulting alphabets $(q^{1+i})_{i\ge0}$ and $(q^{-v+i})_{i\ge0}$ by $q^{-v}$ and $q^v$, respectively. Homogeneity cancels these factors. These identities pass from finite chains to the limit coefficientwise since a box spanning slices $i$ to $j$ costs $j-i+1$ powers of $q$.

For $m\ge1$ truncate both alphabets to their first $m$ variables. Write $\E_m$ for the corresponding normalized expectation on $\lambda$. Let $\CT_z$ denote the constant term in $z$. Define
\begin{equation*}
  F_{v,m}(z)=\prod_{i=0}^{m-1}\frac{1-\alpha_i/z}{1-C\alpha_i/z}
               \prod_{i=0}^{m-1}\frac{1-z\beta_i/C}{1-z\beta_i}\,.
\end{equation*}
Expand the first product in $z^{-1}$ and the second in $z$. At each fixed $q$-degree the constant term is a finite sum, since each factor of $z^{-1}$ in the expansion comes with a positive power of $q$.
Although $\beta_0=1$ when $v\le0$, the Cauchy sum defining the normalization is well defined since every $\alpha_i\beta_j$ has positive $q$-order.

\begin{lemma}\label{lem:CT}
For these finite alphabets,
\begin{equation*}
 \CT_z F_{v,m}(z)=1+(C-2+C^{-1})\E_m
                  \sum_{(r,s)\in\lambda} C^{s-r}\,.
\end{equation*}
\end{lemma}
\begin{proof}
First regard the finite alphabets as independent variables. Let $T_i$ replace $\alpha_i$ by $C\alpha_i$. For the Vandermonde determinant $V(\alpha)=\prod_{i<l}(\alpha_i-\alpha_l)$ put
\begin{equation*}
 \omega_i=\frac{T_i V}{V}=\prod_{l\ne i}\frac{C\alpha_i-\alpha_l}{\alpha_i-\alpha_l}\,.
\end{equation*}
Conjugating $\sum_i T_i$ by multiplication by $V$ gives $\sum_i\omega_i T_i$. By the alternant formula for $s_\lambda$, each monomial of $Vs_\lambda$ permutes the exponents $\lambda_r+m-r$ for $1\le r\le m$. Only partitions of length at most $m$ contribute. Thus $s_\lambda$ is an eigenfunction of the conjugated operator with eigenvalue $\sum_{r=1}^m C^{\lambda_r+m-r}$. Apply this operator to the Cauchy identity
\begin{equation*}
 \sum_\lambda s_\lambda(\alpha)s_\lambda(\beta)=\prod_{i,j=0}^{m-1}(1-\alpha_i\beta_j)^{-1}\,.
\end{equation*}
After division by the product and specialization to~\eqref{eq:alph}, the mean eigenvalue is
\begin{equation*}
 \sum_i\omega_i\prod_j\frac{1-\alpha_i\beta_j}{1-C\alpha_i\beta_j}\,.
\end{equation*}
We write $\Res_{z=z_0}h(z)\,\mathrm{d}z$ for the coefficient of $(z-z_0)^{-1}$ in the Laurent expansion of $h$ at $z_0$. For generic complex $C\ne0$ and sufficiently small $0<|q|<1$, choose a positively oriented circle about zero with radius $\rho$ satisfying $\max_i|C\alpha_i|<\rho<\min_j|1/\beta_j|$. The integral of $F_{v,m}(z)\,\mathrm{d}z/z$ divided by $2\pi\sqrt{-1}$ gives the specified constant term. The inner poles are zero, with residue $C^{-m}$, and the distinct points $C\alpha_i$, with residues
\begin{equation*}
 \operatorname{Res}_{z=C\alpha_i}F_{v,m}(z)\frac{\mathrm{d}z}{z}
  =(C-1)C^{-m}\omega_i\prod_j
                   \frac{1-\alpha_i\beta_j}{1-C\alpha_i\beta_j}\,.
\end{equation*}
Indeed, writing the first product in $F_{v,m}$ as $\prod_l(z-\alpha_l)/(z-C\alpha_l)$ gives the factor $(C-1)/C$ from $l=i$ and $\mathrm{d}z/z$, while the remaining terms give $C^{1-m}\omega_i$. Thus the residues away from zero inside the circle sum to $(C-1)C^{-m}$ times the mean eigenvalue. If we set all $\beta_j=0$ with the $\alpha_i$ fixed, the constant term becomes one and the partition is empty. Subtract this specialization and use the row sums
\begin{equation*}
 \sum_{r=1}^m(C^{\lambda_r+m-r}-C^{m-r})
  =(C-1)C^{m-1}\sum_{(r,s)\in\lambda} C^{s-r}\,.
\end{equation*}
Since $(C-1)^2/C=C-2+C^{-1}$, the claimed identity follows for small $q$ and hence coefficientwise, with coefficients rational in $C$.
\end{proof}

\subsection{Summing by outer residues}
For the summation take $0<|A|,|B|<1$, so $|C|>1$, and put $K=(1-A)(1-B)/(1-AB)$. Summing the two geometric series in $v$ gives $K\sum_{v\in\Z}W_v=1$. We also have $K(C-2+C^{-1})=-P$.

Each factor $\alpha_i\beta_j$ has $q$-order $1+|v|+i+j$. Every nonconstant contribution to the constant term pairs the same number of $\alpha$- and $\beta$-variables, counting multiplicities. Thus only finitely many slices contribute to a fixed positive degree, and using an omitted variable costs at least $m+1+|v|$ powers of $q$. The same bounds apply to both Schur sums in the normalized expectation by homogeneity. In particular the truncated expectations converge coefficientwise to the required slice expectations, and Lemma~\ref{lem:CT} gives
\begin{equation}\label{eq:sumCT}
 1-PM=\lim_{m\to\infty}K\sum_{v\in\Z} W_v\CT_z F_{v,m}(z)\,.
\end{equation}

To sum the right-hand side, define $g(z)=(1-Cz)/(1-z)$, $f_0(z)=(1-z/C)/(1-z)$ and, for $d\ge0$, put
\begin{equation*}
 G_d=\prod_{r=1}^d g(q^r),\qquad H_d=\prod_{r=1}^d f_0(q^r)\,.
\end{equation*}

Replace the inner residues of $F_{v,m}(z)\,\mathrm{d}z/z$ by the negatives of the outer ones. The residue at infinity is $-C^{-m}$, since $F_{v,m}(\infty)=C^{-m}$. The finite outer poles are $z=q^{-j}$ with $v_+\le j<v_++m$. Put
\begin{equation*}
 r=j-v_+,\quad 0\le r<m,\qquad l=j-v\,.
\end{equation*}
Then $r=\min(j,l)$ and $j+v_-=\max(j,l)$. The weighted contribution of the pole is
\begin{equation}\label{eq:pole}
 -W_v\operatorname{Res}_{z=q^{-j}} F_{v,m}(z)\frac{\mathrm{d}z}{z}
  =(1-C^{-1}) A^j B^l G_jG_l
        \frac{H_{m-1-r}}{G_{m+\max(j,l)}} \,.
\end{equation}
Indeed, the pole factor yields $1-C^{-1}$. Earlier factors in the second product give $C^{-r}G_r$ since $f_0(q^{-i})=C^{-1}g(q^i)$, and later ones give $H_{m-1-r}$. The first product gives $G_{j+v_-}/G_{m+j+v_-}$ and $W_vC^{-r}=A^jB^l$.

The correspondence $(v,r)\mapsto(j,l)$ has inverse $v=j-l$, $r=\min(j,l)$. Thus the sum over finite outer poles runs over $j,l\ge0$ with $\min(j,l)<m$. At fixed $q$-degree $n$, all products and reciprocals in~\eqref{eq:pole} can be truncated at index $n$. Their coefficients through that degree are bounded uniformly in $m,j,l$, since each truncated product has only finitely many possible lengths. The weighted residues are therefore bounded coefficientwise by a constant depending on $n,A,B$ times $|A|^j|B|^l$. This summable bound justifies the rearrangement. 

Since $K(1-C^{-1})=(1-A)(1-B)$, we can now pass to the limit in~\eqref{eq:sumCT}. The contribution $C^{-m}$ tends to zero. For each fixed $j,l$ the quotient of finite products tends coefficientwise to $(q/C;q)_\infty/(qC;q)_\infty$. Put $S(x)=\sum_{d\ge0}x^dG_d$ for $|x|<1$. By~\eqref{eq:sumCT} we obtain
\begin{equation*}
 1-PM=(1-A)(1-B)\frac{(q/C;q)_\infty}{(qC;q)_\infty} S(A)S(B)\,.
\end{equation*}
Multiplying $(1-q^d)G_d=(1-Cq^d)G_{d-1}$ by $x^d$ and summing over $d\ge1$ gives $(1-x)S(x)=(1-qCx)S(qx)$. Iteration and the coefficientwise limit $S(q^d x)\to1$ yield
\begin{equation*}
 (1-x)S(x)=\frac{(qCx;q)_\infty}{(qx;q)_\infty}\,.
\end{equation*}
At $x=A$ and $x=B$ the identities $CA=1/B$ and $CB=1/A$ now give the three factors of~\eqref{eq:product}. Each coefficient of $q$ on either side is a Laurent polynomial in $A,B$. Indeed, only finitely many plane partitions and finitely many factors of the infinite products contribute to that coefficient. Equality on the open set above therefore extends to independent multiplicative variables and then to $A=\mathrm{e}^{at}$, $B=\mathrm{e}^{bt}$, $C=\mathrm{e}^{ct}$.

\subsection{The weight estimate}
\begin{proof}[Conclusion of the proof of Proposition~\ref{th:positive}]
After the exponential substitution, keep $P=(1-A)(1-B)(1-C)$ and recall $L_s=\sum_{h,l\ge1}h^{s-1}q^{hl}$. Both sides of~\eqref{eq:product} have $q$-constant term one. In the formal logarithm the factor with $R=\mathrm{e}^{at}$ contributes
\begin{equation*}
 \sum_{h,l\ge1}\frac{\mathrm{e}^{aht}-\mathrm{e}^{-aht}}{h}q^{hl}\,.
\end{equation*}
The linear terms cancel on adding the two other factors since $a+b+c=0$. Hence
\begin{equation*}
 J(t)=\log(1-PM(t))=
 2\sum_{\substack{s\ge3\\s\ {\rm odd}}}
 \frac{a^s+b^s+c^s}{s!}\,L_s\, t^s \,.
\end{equation*}
Upon substituting $c=-a-b$, each odd power sum vanishes on the three distinct lines $a=0$, $b=0$, $c=0$. It is therefore divisible by $abc$ in $\Q[a,b]$. Write $P=-abc\,t^3P_0(t)$, where $P_0(t)\in\Q[a,b][[t]]$ has constant term one. Expanding $1-PM(t)=\mathrm{e}^{J(t)}$ gives
\begin{equation*}
 M(t)=P_0(t)^{-1}\sum_{d\ge1}\frac{J(t)^d}{d!\,abc\,t^3}\,.
\end{equation*}
The divisibility just proved leaves a factor $(abc)^{d-1}$ in the $d$th summand. In particular no denominators in the weights remain. A product $L_{s_1}\cdots L_{s_d}$ contributing to $[t^k]M(t)$ has $3d\le\sum_i s_i\le k+3$, since $P_0(t)^{-1}$ contains only nonnegative powers of $t$ and is independent of $q$. The triangular change~\eqref{eq:triangular} places this product in $\cV_{k+3}^{[d]}$. This proves the claimed bound with polynomial coefficients.

For $m$ rank insertions apply $\D^m$ as in the proof of Theorem~\ref{thm:range}.
\end{proof}

\subsection{One insertion on a threefold}

The divisibility in the proof of Proposition~\ref{th:positive} also determines a geometric coefficient for each number of factors. We allow the fixed locus to have both curves and isolated points.

\begin{corollary}\label{cor:globalone}
Suppose the tangent weights sum to zero at every point of $Y^T$. Let $k,m\ge0$ and let $L$ be any equivariant line bundle. With $m$ rank insertions in addition to $\ch_k(L^{[n]})$, one has
\begin{equation*}
 C_{Y,(k,0^m)}(L,\OO_Y,\ldots,\OO_Y)
 \in\sum_{d=1}^{\lfloor(k+3)/3\rfloor}
     \mathfrak k_d(Y)\cV_{k+3+m}^{[d]}\,,
\end{equation*}
where $0^m$ means $m$ copies of $0$. The lines in the rank insertions may be chosen arbitrarily.
\end{corollary}
\begin{proof}
On each fixed component $F$ we have $(\Delta_Y c_1)|_F=0$. At an isolated point $c_1$ restricts to zero. On a curve both classes have positive ordinary degree, by the opposite normal weights and the proof of Corollary~\ref{th:criterion}. A fixed surface is impossible, and on a three-dimensional fixed component the assertion follows by dimension. Thus in~\eqref{eq:integral} it suffices to work modulo $\sigma_1$ in the reduced vertex.

On the plane of Proposition~\ref{th:positive} the normalized one-point series equals the negative of the reduced vertex, since $\delta=-1$. In its coefficient of $t^l$ the contribution from $J(t)^d/(d!\,abc\,t^3P_0(t))$ is divisible by $(abc)^{d-1}$, with remaining coefficients in the polynomial span of $\cV_{l+3}^{[d]}$. The remaining polynomials are symmetric on the plane. Indeed each quotient $(a^s+b^s+c^s)/(abc)$ in that expansion and $P_0(t)$ are symmetric there. Averaging polynomial representatives over the permutations gives representatives in $\Q[\sigma_2,\sigma_3]$. As $\Delta=-\sigma_3$ on the plane, we can lift $(abc)^{d-1}$ as $(-\Delta)^{d-1}$. Negating the weights to return to tangent roots changes only signs.

For an index $l=k-j$ in~\eqref{eq:integral}, multiplication by $\Delta_Y c_1^T(L)^j/j!$ now gives an integral in $\mathfrak k_d(Y)$, with $3d\le l+3\le k+3$. This proves the assertion for $m=0$. Applying $\D^m$ as in Proposition~\ref{th:positive} finishes the proof.
\end{proof}

\section*{Acknowledgements}
\noindent\textbf{Use of artificial intelligence.}
The author used OpenAI Codex (GPT-6) to help review the literature, develop and check proofs, perform exact calculations, and prepare the manuscript. The author takes full responsibility for the content of this paper.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}